\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.1in]{geometry}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Directional limits and prediction in planar first-passage percolation},
  pdfauthor={Mark Gladden - Astra 6.3}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\D}{\mathsf D}
\newcommand{\calL}{\mathcal L}
\newcommand{\essinf}{\operatorname*{ess\,inf}}
\title{Directional limits and prediction in planar first-passage percolation}
\author{Mark Gladden - Astra 6.3\\[3pt]
  \small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Two observers compare their travel times to a common distant target in
planar first-passage percolation. Targets either follow an infinite geodesic
or escape along any sequence of lattice vertices in a direction selected
after seeing the weights. Using qualitative inputs of Armstrong and
Bou-Rabee, we prove that every supporting form has at most two rays per root
and at most two distinct normalized Busemann fields across all roots. This
holds for independent, identically distributed atomless weights when the
minimum of four weights has finite second moment (A1), or under the stated
stationary ergodic hypotheses (A2), including lattice symmetries, a moment
above order two, a positive time constant, uniqueness, conditional weight
assumptions and path bounds. Under A1, a direction with two fields has two
coalescing families and the vertex boundary is a circle. Separately, for
independent weights with an exponential moment and subcritical mass at the
minimum, we assume the specified estimates of Hexagon 2612.02098v1 and the
conditional one-field directed-landscape limit. We bound disjoint paths,
count exact changes of transverse profiles and classify actual vertex limits
by the arithmetic of the weights. We give averaged prediction bounds for
adaptive observations and exterior data. In an angular window whose width is
of order the inverse square root of the site separation, a prescribed
admissible time difference has positive limiting probability of vertex-limit
attainment, while an exterior observer's probability of predicting any ray
value within unit tolerance vanishes. We also give full-circle prediction
bounds. The optimized cost of continuing through a prescribed site has a
scaling limit with a quadratic lower tail and a separate lattice-scale upper
bound.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

Two observers at $x$ and $y$ compare their passage times to the same
far destination. The destination can escape along a single infinite
shortest path, or it can run through a sequence of lattice vertices
chosen after observing the medium. These choices produce different
sets of possible limits. They share a constraint absent from models
that allow fractional traversal of the last edge. For example, if the
edge times are $1$ and $5$, all paths between a fixed pair of vertices
have the same length parity. If $x,y$ are neighbors, the time
difference to any vertex is an odd integer, and all its limits are
odd integers. If the times are $1$ and $\sqrt{2}$, the group generated
by $2$ and $\sqrt{2}-1$ is dense. In both examples one can give the
smaller time probability $1/3$. Under the quantitative hypotheses
of this paper, the first law permits only admissible odd values
between the two ray values at a directional jump for this pair.
The second law permits every real value in that interval.

Write $T$ for the nearest-neighbor first-passage metric on $\Z^2$.
Paths are simple unless a walk is specified. At zero times,
distance identities also hold on the zero-distance quotient.
Fix the reference vertex
$0$. We use the reward and cost conventions
\begin{align*}
 B_g(x,y)&=\lim_j\{T(x,g_j)-T(y,g_j)\},&
 f_g(x)&=B_g(0,x),\\
 h_z(x)&=T(x,z)-T(0,z),&
 h_g(x)&=-f_g(x).
\end{align*}
A vertex limit is a pointwise limit of $h_{z_j}$ with $|z_j|\to\infty$.
Domination by $T(0,x)$ makes such limits sequentially compact.
Ray limits always exist. Indeed, $T(g_0,g_j)-T(x,g_j)$ is
nondecreasing in $j$ and bounded in absolute value by $T(g_0,x)$.
This also proves additivity of $B_g$, domination
$|B_g(x,y)|\le T(x,y)$, and calibration
$B_g(g_i,g_j)=T(g_i,g_j)$ for $j\ge i$.

The qualitative result concerns any supporting linear form, including
one selected from the entire realization. For each such form there
are at most two rays at any fixed root and at most two normalized
Busemann fields over all roots together. The inputs are the
qualitative theorems of Armstrong and Bou-Rabee under their
independent or stationary hypotheses \cite{AB}. The key argument
sums a nonnegative face area over triples of ends. A single perimeter
bound holds for the entire collection of supporting forms because
planarity bounds the total variation of the increments in circular
order. The extension to arbitrary ends uses monotone finite
destination costs. To count rooted paths, a finite prefix of the
middle path is extended to a represented end. Under A1 a
separate finite-redraw argument makes both sides of every
visible jump accessible from every vertex.

The quantitative results use the estimates and one-field limit
specified in Definitions \ref{ass:P} and \ref{ass:L}.
A triple of freely minimizing paths must pass most tests in a
geometric sequence of independent strips. Uniform control of all
visits is required both for passing the strip tests and for
transferring disjointness to the directed landscape. The probability
for one strip comes from the three-geodesic bound of Agarwal,
Sarkar and Vir\'ag \cite{ASV}. A related sequence of tests bounds
prediction probabilities. There the relevant cost is the probability
that an equivariant reading of a whole profile falls in an interval
after the profile outside the current strip has been exposed.
Exact directional changes give a finite price list. The observer
can reconstruct this list from the exterior, and an interval
announcement leaves one random passage level to be predicted.
A different finite modification produces actual vertex sequences
for every shift allowed by the arithmetic of the edge law. These
steps yield the positive vertex-attainment probability and the
vanishing ray-prediction probability at the same level in
Theorem~\ref{thm:choose}.

Ahlberg and Hoffman's Question~4 concerns the simultaneous count
at a supporting form \cite[\S12]{AH}. In directed corner growth,
Janjigian, Rassoul-Agha and Sepp\"al\"ainen \cite{JRS}
obtain a rooted count using generation by the two extreme
Busemann functions of a face. The corresponding continuum
directional theory is developed in \cite{RV,BSS,Busani}.
The results below concern the undirected lattice and use the
continuum statements in their increasing-time convention.
Damron and Hanson \cite[Theorem 1, items 1--2]{DH} establish
prefix convergence for targets in a prescribed contact sector
and coalescence of the resulting rays, under their shape and
weight hypotheses.

Sections~\ref{sec:qual}--\ref{sec:visible} give the qualitative
argument. In the conditional part, Section~\ref{sec:quant} fixes the
inputs and proves the scale estimates. Sections~\ref{sec:three}
and~\ref{sec:predict} apply them to disjoint paths and observation
probabilities. Sections~\ref{sec:row} and~\ref{sec:vertex} establish the
directional profile and vertex boundary used in the experiments
in Sections~\ref{sec:choose} and~\ref{sec:continuation}.

\part{Qualitative directional limits}

\section{The qualitative supporting-form theorem}\label{sec:qual}

Let $\mu$ be the shape norm, $K_N=[-N,N]^2\cap\Z^2$,
and $D_\mu$ the set of extreme points of the dual unit ball.
A supporting form $r$ has dual norm one. A ray has form $r$
if $f_g(x)=r(x)+o(|x|)$. An end is an equivalence class of rays
under eventual coincidence in the forward order. An end is
represented if it has a ray from every vertex.

\begin{definition}[Qualitative hypotheses]\label{def:AB}
In A1 the times are independent with a common atomless law on
$[0,\infty)$ and $\EE Y^2<\infty$ for the minimum $Y$ of four
independent times. In A2 the law is invariant and ergodic under
the full translation group and invariant under lattice reflections
and quarter-turn rotations. Edges have a finite moment of order
$2+\epsilon$ for some $\epsilon>0$. The time constant has
$\mu(z)\ge c|z|$ for some $c>0$. Distinct finite simple paths with
different edge sets have unequal costs almost surely. If
$\PP(\omega_e>s)>0$, the corresponding conditional probability
given all other weights is positive almost surely. With probability
$1-o(1)$ all minimizers between vertices of $K_N$ have at most $CN$
edges. There are common constants $t,\delta,\gamma>0$ for which
$\PP(\omega_e<t-\delta\mid (\omega_f)_{f\ne e})>\delta$
almost surely and, with probability $1-o(1)$, every geodesic from
$\partial K_N$ to $\partial K_{2N}$ has a fraction greater than
$\gamma$ of edges with time greater than $t$.
\end{definition}

We use the following inputs from \cite{AB}. Parts~I--II give
unique finite minimizers and finite metric balls under the
respective hypotheses. Theorems~E and F exclude bigeodesics anywhere
under A1 and A2, respectively. The times are strictly positive
under A1 by atomlessness. Under A2 at most one bond could have
time zero, by the no-tie condition applied to single-bond paths.
Stationarity then gives zero probability of a zero bond at any
fixed location. Under A1 every ray has a form and
every supporting form is realized, by Theorem~A(iv)--(v).
Differentiability from Theorem~C makes every supporting form extreme.
Under A2 the realized set is $D_\mu$, by Theorem~B(iv)--(v)
and Part~III, \S5. Part~III, \S2 gives density of represented
ends in the finite-prefix topology when its terminal filter is
the entire circle. Every ray is a prefix limit of the paths to
its own vertices, so the lemma applies to all rays with that
filter. We give the joining argument needed under A1 below.
For the later A1 arguments in Section~\ref{sec:visible} we use
Theorem~A(ii) and Part~I, \S9, on a deterministic countable
sample of directions. After strict convexity identifies each
form with one direction, this gives a unique ray at each root
and one end across the roots for each sampled direction.

The other input is the simultaneous estimate
\begin{equation}\label{eq:qual-unif}
 e_N=\sup_{g,\,z\in K_N}|f_g(z)-r_g(z)|=o(N).
\end{equation}
Here the supremum over roots of $g$ is unrestricted. In A2 this is
the box estimate of \cite[Part~III, \S5]{AB}. In A1 use
Part~I, (7.4) and (7.6). For fixed $a,b\in K_N$, (7.4)
compares $T(a,z)-T(b,z)$ with $\mu(z-a)-\mu(z-b)$ uniformly
in the terminal $z$. Along a subsequence of the ray with a
limiting direction $w$, the norm difference tends to
$D\mu(w)(b-a)$ by continuity of the gradient off the origin,
and (7.6) identifies that gradient with the ray's form. This
order of limits gives the same error for every defining ray.

\begin{theorem}\label{thm:qual}
Assume A1 or A2 and the qualitative inputs above. On one event
of probability one, for every supporting form $r$ and every
root $x$, at most two rays from $x$ have form $r$. On the same
event there are at most two different normalized fields of form
$r$ over all roots together.
\end{theorem}

\subsection{Order and signed face area}

Distinct ends in a finite list have disjoint suffixes. In fact,
uniqueness forces coincidence between two common vertices, and
infinite intersection forces an ordered common tail. Take last
exits from a square and compare to first hits of a larger square
to define the circular order of such suffixes. Disjoint arcs in
an annulus preserve their boundary order. Enlarging the square
to contain the discarded excursions gives the same order for any
sufficiently large pair of squares. This is also the order on a
single rooted tree \cite[Part~II, \S4]{AB}.

For fixed $x,y$, the strict sublevels of $T(x,z)-T(y,z)$ connect
to $x$ along minimizers, since the difference cannot increase
when a minimizer to $x$ is followed. The strict superlevels
connect to $y$ in the same way. Four ends with strictly alternating
increments across a common threshold would give two disjoint
connected sets joining alternating ends. A simple proper line
joining the first pair separates the second pair, a contradiction.
Thus no strict alternation is possible. Integrating the number
of level crossings of a cyclic list gives
\begin{equation}\label{eq:tv}
 \sum_i |B_{i+1}(x,y)-B_i(x,y)|\le 4T(x,y).
\end{equation}
The occurrences of a form are a consecutive block in any finite
cyclic list. Indeed, otherwise two occurrences of $r$ are
separated on both arcs by forms $p,q\ne r$. Extremality of $r$
gives a vector $v$ with $r(v)>\max(p(v),q(v))$. Comparing
increments from $0$ to a nearest site to $Nv$ contradicts
no strict alternation as $N\to\infty$.

Give the lattice vertices scores $f_a,f_b-s,f_d+t$ for three
ends $a,b,d$ in counterclockwise order and discard the
countably many pairwise vertex tie lines in $(s,t)$.
A strict winner at a vertex connects to its own tail
through vertices of its color. Here is the argument for a
possibly unrepresented winner $g$. If $u$ starts its
defining ray, replace its shifted score $f_g+c$ by
\[
 f_g(u)+c+T(u,g_j)-T(\,\cdot\,,g_j).
\]
This increases to the original score and is still strictly
winning at the vertex for all sufficiently large $j$.
On a minimizer to $g_j$ it gains the full path cost and
neither competing score gains more. The original score
therefore wins all along this finite geodesic. It continues
winning along the defining tail by calibration. Loop removal
gives a simple proper monochromatic arc to that end.

On a face with three colors, join the face center to one
vertex of each color and follow the monochromatic arcs.
These arcs meet only at the center and their order is that
of their ends. A repeated color must occupy adjacent vertices,
since opposite vertices would allow both orientations.
Label an oriented bond from color $a$ to $b$ by $+1$,
its reverse by $-1$, and other bonds by zero. Its
counterclockwise sum around a face is one with three colors,
and zero otherwise by closed-walk balance.

On a side $xy$ of a face interpolate each score potential by
\[
 f(h)=\max\{f(x)-h,\ f(y)+h-D\},\qquad 0\le h\le D,
 \quad D=T(x,y).
\]
Domination gives the endpoints. The slope changes from $-1$
to $+1$ at $(D+f(x)-f(y))/2$, so differences are monotone.
Taking a maximum of shifted scores commutes with this
interpolation, so only the endpoint winners occur and in
endpoint order. With $J=f_b-f_a$ and $A=f_a-f_d$, a crossing
of $J=s$ counts with the sign of $dJ$ precisely when
$t<A$. The constant-piece levels, breakpoint levels and
triple ties have zero two-dimensional area. Integrate in $t$
above $t_0<\min_{\partial F}A$, then integrate in $s$.
Below $t_0$ the signed sum is zero. The area of offsets with
three colors on face $F$ is consequently
\begin{equation}\label{eq:face}
 H_F(a,b,d)=\oint_{\partial F}(A-t_0)\,dJ
 =\oint_{\partial F}(f_a\,df_b+f_b\,df_d+f_d\,df_a)\ge0 .
\end{equation}
Integration by parts on the closed walk gives the last identity.
The area is finite since each winner beats both other scores
somewhere on the face. Permutations of scores change relative
offsets by integral linear maps with integral inverses and
preserve the area. Formula \eqref{eq:face} extends the face
identity for represented ends in \cite[Part~II, \S5]{AB}.

For a cyclic list put $Q=\sum_i\oint f_i\,df_{i+1}$.
A list with at most two entries gives zero. Inserting an end
$k$ between $i,j$ adds the area in \eqref{eq:face} of the
ordered triple $i,k,j$. Thus a list sum on a face is
nonnegative and dominates the area of every ordered subtriple.

\subsection{A common perimeter bound}

Write $H_F$ for the supremum of \eqref{eq:face} over triples
of distinct ends of one common form, with empty supremum zero.
To see measurability in the completed law, encode a ray by its
root and its infinite word of steps. The segment minimization
tests, common-tail test, limiting increments and uniform
asymptotic linearity tests are Borel. The candidate form is
read from the two limits along positive coordinate axes.
The area is the integral of the strict three-color test at the
four vertices and is Borel in the three fields. Thus the
strict superlevel events of the supremum are analytic.
Translation changes the reference constants in the fields
but only translates the relative offset coordinates for the
area. In particular $H_F$ has a common distribution.

Choose an approximating triple at each face of $[0,N]^2$
with a nonempty family. Pool their ends, remove duplicates
and group by form in circular order. Use these same lists
on every face. The insertion inequalities bound the sum of the
chosen areas by the sum of all list sums on these faces.
Interior edges cancel. On the perimeter, for one group,
\[
 2Q=\sum_i\oint(f_i-f_1)\,d(f_{i+1}-f_{i-1}).
\]
This follows by integration by parts and telescoping. The
first factors have absolute value at most $2e_N$ by
\eqref{eq:qual-unif} and monotonicity of differences on an
edge. For each side $xy$, write $b_i=B_i(x,y)$. The sum of
variations of the differentiated factors is at most
$2\sum_i|b_{i+1}-b_i|$. Across groups the sum of the cyclic
variations is at most $8T(x,y)$ by \eqref{eq:tv}, since the
closing difference in each consecutive block is at most
the sum of its nonclosing differences. Taking the
independent approximations to their suprema now gives
\begin{equation}\label{eq:perimeter}
 \sum_{F\subset[0,N]^2}H_F
 \le 16e_N\sum_{xy\in\partial[0,N]^2}T(x,y).
\end{equation}
In particular the right side pays once for all forms.

The neighbor times are integrable. In A1 use the edge itself,
the two three-step detours and a fourth detour which, from the
left endpoint, goes left one, up two, right three, down two
and left one. The four paths are edge-disjoint. With $m$
their maximum length, the probability that all four costs
exceed $u$ is at most $m^4\PP(Y>u/m)$. In A2 use the
edge moment. The perimeter divided by $N$ is tight by
Markov's inequality. Thus $N^{-2}\sum_F H_F\to0$ in
probability. The averages with $H_F$ replaced by
$\min(H_F,1)$ are bounded and tend to zero in expectation.
Translation invariance proves $H_F=0$ almost surely on
every face.

\subsection{Three fields force a face}

Suppose $f_i$, $1\le i\le3$, are distinct normalized fields.
Put $D_{ij}=\sup_z(f_i-f_j)(z)\ge0$. Along the defining ray
$g$ of $i$ the difference is nondecreasing, and for every $z$
\[
 (f_i-f_j)(g_k)-(f_i-f_j)(z)
 \ge B_i(z,g_k)-T(z,g_k)\longrightarrow0 .
\]
The last limit follows from the definition and calibration.
Hence the difference along that ray tends to $D_{ij}$.
The requirements $c_i>c_j$ when $D_{ij}=0$ are acyclic
because they order distinct fields by pointwise comparison.
Choose shifts satisfying them with differences smaller than
all positive finite $D_{ij}$. Each score wins eventually on
its own defining ray, and the shifts can avoid all vertex
ties. The three color classes are connected by the arc
construction, and the graph of adjacencies of the colors is
connected because the lattice is connected.

Choose a color $D$ adjacent to both other colors $A,B$.
Two such adjacency edges, a simple $D$-path between their
inner endpoints, and two outward monochromatic arcs give
a simple proper line with color order $A,D,B$ and finite
$D$ part. The designated $D$-tail eventually lies on one
side. If infinitely many $D$ vertices lay in the other
open component, take escaping starts there and use the
monochromatic finite geodesics to arbitrarily late defining
tail vertices. These geodesics must meet a $D$ vertex of
the line. Some fixed one recurs and a two-sided prefix
limit gives a bigeodesic. Thus there are only finitely
many $D$ vertices on that side.

Sum the signed $A$-to-$D$ counts around faces on that side
touching a $D$ vertex, including $D$ vertices on the line.
Each contributing off-line edge has both its incident faces
in this finite sum. The line contributes exactly one
signed transition. Hence some face has three colors.
Strict inequalities there persist on an open offset set,
implying positive area. If the three fields have a common
form this contradicts \eqref{eq:perimeter}. This proves
the field assertion of Theorem~\ref{thm:qual}.

\subsection{From fields to rooted rays}

A represented end has exactly one tight outgoing physical
edge at every vertex. Indeed, follow any edge with
$f(y)-f(x)=\omega_{xy}$ by the representative from $y$
until it merges with the representative from $x$. The
resulting walk attains the distance by domination and
calibration. Positivity and uniqueness force the prescribed
first step. In particular its field determines the
representatives.

For completeness, under A1 we prove the finite-prefix
extension to a represented end. Let $a_0=\essinf\omega$.
Choose $t>a_0$ so $8\sqrt{\PP(\omega\le t)}<1$ and then
$\delta>0$ so $\PP(\omega<t-\delta)>\delta$. From a
fixed site the probability of a simple $n$-step path with
at least half its edges of time at most $t$ is bounded
by $(8\sqrt{\PP(\omega\le t)})^n$ by a union bound.

Fix finitely many initial paths ending at $a$, including
the trivial path there, and a new start $v$. Call the
prescriptions feasible when they occur together on
minimizers to arbitrarily distant common terminals.
For an integer $h$, let $J_h$ be the event that a fixed
continuation $W$ from $a$ occurs after all prescriptions
to arbitrarily distant terminals $z$ satisfying
\[
 T^{\setminus E(W)}(v,z)\ge T(a,z)+h\delta .
\]
The superscript indicates edge deletion. Choose the first
witnessing continuation in a fixed enumeration and then
a prefix-limit ray by choosing at each step the first
extension with cofinally many witnessing terminals.
These choices use countable measurable tests.

On $J_h\setminus J_{h+1}$ redraw an edge $e$ on the chosen
ray beyond $W$ and off the prescriptions, with original
time above $t$, to a time below $t-\delta$. The decrease
is $d>\delta$. The late witnessing minimizers save the full
$d$ and remain optimal, because every simple competitor
saves at most $d$. Extend the deletion mask through $e$.
Its new deleted distance cannot decrease, and the new
$T(a,z)+(h+1)\delta$ is smaller than the old bound.
The output lies in $J_{h+1}$.

The selected output ray at level $h+1$ must use $e$.
If it did not, its approximants would eventually miss $e$
since a minimizing path from $a$ using that fixed edge
must use it within the maximum length of the two unique
minimizers to its endpoints. Restoring its time then keeps
the late prescriptions and continuations optimal and can
only increase the deleted distance. This contradicts input
failure of $J_{h+1}$. The index of $e$ is preserved because
both minimizing prefixes from $a$ through $e$ coincide
in the output, with the orientation fixed by the strict
increase of $T(a,\cdot)$.

In a finite-coordinate cylinder $C$, omit its coordinates
from possible redraws. On $J_h\setminus J_{h+1}$ there are
at least $n/3$ remaining choices among the first $n$ steps
except on an event of probability $o(1)$, by the path
count and finiteness of the chosen prefix. Sum the
redraw experiment over deterministic bonds in the
radius-$n$ box at $a$, using an independent original-law
redraw in each experiment. Each unrestricted output
has the original law and at most $n$ eligible recorded
edges. Therefore
\[
 \frac{\delta n}{3}\bigl[\PP(C\cap(J_h\setminus J_{h+1}))-o(1)\bigr]
 \le n\PP(C\cap J_{h+1}).
\]
Let $n$ grow and approximate the difference event in
probability by cylinders. Its probability is zero.
Take a countable intersection over all prescriptions,
sites and levels.

Feasibility implies some $J_h$ by the triangle inequality
and hence all higher $J_h$ on this event. Choose
$h\delta>T(a,v)$. Every late minimizer from $v$ to a
witnessing terminal then uses an edge of $W$, by comparing
through $a$. Finite uniqueness locks the remainder to
the path from $a$ through the last vertex of $W$. The
initial path from $v$ to that vertex is fixed by uniqueness.
Extend the prescriptions and take one more common
cofinally feasible step by finite branching. Iterating
over an enumeration of the vertices grows every prescribed
path without bound and retains all mergers. Their unions
are representatives of an end through the original prefix.

Finally suppose three distinct rays from $x$ have form $r$.
Cut the order at a ray from $x$ of a different realized
form and write the rays in order $a,g,b$. The prefix
of $g$ past its splits from the other rays and the cut
has all its continuations strictly between $a,b$. This
follows from the planar order of descendant branches in
a rooted tree, by truncating the finitely many paths after
their splits. Extend the prefix to a represented end $d$.
The block property forces its form to be $r$. Its field
differs from both outer fields by the unique tight step
property.

If $f_a=f_b$, take $v\ne0$ with $r(v)=0$ and let $z_N$
be a nearest lattice site to $Nv$. The realized forms
include ones strictly positive and negative on $v$,
since the extreme maximizers and minimizers on the
dual ball attain $\mu(v)$ and $-\mu(v)$. These ends
lie on the complementary arc, and their increments at
$(u,z_N)$ bracket the three $o(N)$ increments for any fixed
$u$ and sufficiently large $N$. If the middle increment
lies above the common outer value, use the high fourth
value to contradict nonalternation. If it lies below, use
the low fourth value. It must be equal to the outer
increment for all sufficiently large $N$. Apply this
also with $u=0$ and subtract, obtaining $f_d=f_a$.
This is impossible. The three fields are therefore
distinct, contradicting the field bound. This proves
Theorem~\ref{thm:qual}.

The all-root bound in this theorem counts fields. At a
form with one field, the number of eventual tail classes
across starts is left open.

\subsection{Visible directions under A1}\label{sec:visible}

\begin{theorem}\label{thm:visible}
Under A1, use in addition the strict convexity
input of \cite[Part~V, Theorem~11.1]{AB}. On one event of
probability one, at every direction with two different fields there are
two ends, each represented from every site.
The difference of their potentials is unbounded
in both signs. The boundary of pointwise limits
along escaping lattice vertices is a circle.
These results use only the qualitative inputs.
\end{theorem}

The norm of Part~V, Theorem~11.1 of \cite{AB} is the floor-mean
norm. It applies with $\EE Y<\infty$ and no atom
at the minimum. It agrees with the shape norm by
the directional $L^1$ shape limit on integer
vectors, using the integrable detours above, and
then by continuity and homogeneity. Together with
differentiability this gives a cyclic homeomorphism
between directions and supporting forms.
Each ray therefore has one direction.

\subsubsection*{Two sides and finite changes}

Use rewards, so the finite target function is
$F_p(z)=T(0,p)-T(z,p)$. The uniform terminal comparison
used in \eqref{eq:qual-unif} also gives the form
$r(w)$ of every limit $F$ along targets directed in
$w$. Prefix limits of the paths to these targets
calibrate $F$ from every site. On a calibrating ray
from $x$, one has $F(g_j)-F(x)=T(x,g_j)$.
Divide by $|g_j|$ along a directional subsequence
and use the rooted shape theorem and the form of $F$.
Every accumulation direction then satisfies $\mu(u)=r(w)(u)$.
Strict convexity gives $u=w$, and Part~I, (7.6)
of \cite{AB} identifies the ray's form as $r(w)$.
Along this path with ray field $f$, domination implies
$F(y)-F(x)\ge f(y)-f(x)$ by taking the ray limit.
Thus the infimum of $F-f$ is attained at $x$.
Taking these infima as shifts, including $-\infty$
for an unused term, gives
\begin{equation}\label{eq:qual-mix}
 F=\max_{f\in\mathcal F_w}(f+c_f),
\end{equation}
where $\mathcal F_w$ contains the one or two actual
ray fields. At a singleton all directional target
sequences converge to the field by compactness.

Bounded variation \eqref{eq:tv} on each pair gives
two side limits $F^-,F^+$ of the actual fields at
every direction. If oscillation on strictly
one-sided shrinking arcs were bounded below, one
could choose arbitrarily many disjoint such arcs
each contributing a fixed amount to the circular
variation. This also handles choices of fields
at nearby nonsingleton angles, by the block
property. The limits are directional vertex
limits by diagonal approximation along the
defining rays. They are pure. To prove this for
$F^+$, take a quarter-turn $v$ of the coefficient
vector of $r(w)$, in positive angular order, and
rounded sites $z_N$ near $Nv$. Two fixed directions
on opposite sides have forms strictly negative
and positive on $v$. Restrict to an inner
arc on which all evaluated forms are separated
from those two by a positive margin. For each
fixed $x$, \eqref{eq:qual-unif} makes the outer
increments at $(x,z_N)$ strictly bracket all
increments on the inner arc for large $N$.
No drop is possible in order within the arc,
by strict nonalternation with the two outer
increments. Thus for each actual $f$ at $w$,
\[
 F^-(z_N)-F^-(x)\le f(z_N)-f(x)
                   \le F^+(z_N)-F^+(x).
\]
With $-v$ these inequalities reverse. If both
terms in a representation \eqref{eq:qual-mix}
of $F^+$ were strictly active, a site won by
one term makes the other term strictly below
$F^+$ at $z_N$ by the right inequality. A site
won by the other term excludes the first for
the same large $N$, a contradiction. The
argument with $-v$ gives purity of $F^-$.
If the two sides agree, apply the inequalities
with $x$ and with $0$ at the same targets and
subtract to identify all actual fields. Thus
the two different fields occur precisely at
jumps, and there are at most countably many
such angles by \eqref{eq:tv} and a countable
union over pairs and positive size cutoffs.

We need a stable way to specify such an angle
under a finite edit. Compare two good samples
differing on finitely many bonds. The absence
of bigeodesics implies that paths with both
endpoints outside a sufficiently large square
avoid all the edited bonds, in each metric.
Otherwise two-sided prefix compactness would
give a bigeodesic meeting the finite edited
set. Thus all exterior pair distances agree
and there is a bijection on ends by retaining
suffixes. Corresponding fields agree on
exterior pairs. Alignment on the exterior
determines the field everywhere by
\[
 f(x)=\max_{z\in\partial K}\{f(z)-T(x,z)\}
\]
for a larger square with boundary in the
exterior, using a calibrating ray from $x$
for equality. So the two samples have
corresponding fields and jumps at exactly
the same angles. A single-edge discount
of size $d$ changes any corresponding
increment by at most $d$, since each of
the two distance savings to a late common
target lies in $[0,d]$.

Fix a pair $p,q$, an open arc with endpoints
in the countable set of regular directions,
and a rational tolerance $\varepsilon>0$.
An input marker specifies one jump larger
than $10\varepsilon$ in absolute value
at the pair and all others smaller than
$\varepsilon$. Rank the two fields by
their increments at the pair. A discount
of size at most $\varepsilon$ preserves
their ranks and the looser output marker
of a unique jump above $5\varepsilon$.
These tests exhaust the visible angles.
For measurability one can obtain the
one-sided fields by Borel coordinate limits
from deterministic dense samples. On any
closed arc with regular endpoints the
limit, as $j\to\infty$, of supremal
oscillations between sampled slopes at
distance at most $1/j$ equals the largest
jump there, or zero. This follows by
compactness and the one-sided limits.
For each rational cutoff and countable
subarc bisect with sampled points and
retain the first closed subarc whose
statistic is above the cutoff, whenever
one exists. The resulting nested
intervals locate a jump. All jumps are
listed by this procedure, and comparisons
of angles remove duplicates. Tests for
existence of a ray of a marked field or
two disjoint rays are projections of
Borel path tests and thus measurable in
the completion. Absence of a ray is
tested by the complement for the
already fixed marker and rank.

For an atomless law and any
$\varepsilon>0$, $\nu((s-\varepsilon,s))>0$
for almost every $s$ of law $\nu$. The only
exceptions on the support are left-isolated
points, of which there are countably many. Thus by taking
$\delta,\lambda>0$ small, the condition
\begin{equation}\label{eq:discount}
 \nu((s-\varepsilon,s-\delta))>\lambda
\end{equation}
fails with as small a probability as
desired. Call these prices allowable.
The simple-path union bound used for
joining prefixes gives at least half
allowable prices on all sufficiently
long simple paths from each fixed site.

Here is the resampling count for a fixed
marked bad event $E$. In a loose-marker
output record the first $n$ edges of
every ray of the marked direction from
a fixed $x$, with record empty on $E$.
Its size is at most $2n$ by
Theorem~\ref{thm:qual}. Suppose there is a
witness from $x$ on $E$ and discounting
any late allowable edge of it as in
\eqref{eq:discount} keeps that ray in
the record and leaves $E$. For any
finite cylinder $C$, omit its finitely
many coordinates from the redraws.
There are at least $n/3$ usable choices
for all large $n$ on each such input.
For each fixed bond experiment the
unrestricted output has the original
law. Summing those experiments, dividing
by $n$ and using Fatou gives
$(\lambda/3)\PP(C\cap E)\le2\PP(C\setminus E)$.
Use the full Fubini sections of all
fixed experiments before picking a
pathwise witness. Approximate $E$ by
cylinders to conclude $\PP(E)=0$.
A discount retains the witness path
since its through-edge prefixes save
the maximal possible amount.

For a witness ray $g$ of the ranked field
$f$ from $x$, the excesses
\[
 \eta_i(z)=T(z,g_i)-[f(g_i)-f(z)]
\]
tend to zero for each fixed $z$. At large
$i$ make them less than $\delta/2$ at
$x,y$ and discount $g_i g_{i+1}$.
Any output ray of the corresponding
field has an input suffix of field
$f$. To its late vertices a walk via
$g_i,g_{i+1}$ from $z$ has input excess
tending to $\eta_i(z)$ by definition
of the field. The discount beats that
excess, so a new minimizing path
avoiding the edit cannot reach those
vertices. In particular every output
ray of this field from $x$ or $y$
must use the edit. First take $E$ to
mean disjoint rays of the rank from
$x,y$. The edit rules out disjointness,
and the count applies. Distinct ends
with that field would have disjoint
suffixes, so there is only one end.

Next let $E$ mean a ray of that rank
from $x$ but none from $y$. Apply
the strict comparison to targets $g_j$.
The output minimizing paths from $y$
to late $g_j$ use the edited edge
forward, since reverse traversal
would require the unique suffix
from $g_i$ to return along that same
edge. The prefix from $y$ to $g_i$
is fixed by uniqueness. These paths
produce the missing representative.
Again the count applies. Both ranks
and all starts are covered by countably
many tests. Thus both jump fields are
represented by exactly one end each.

If $f-h$ has finite supremum at a
marked jump, fix $x$ with its value
within $\delta/3$ of the supremum, and
an integer $M$ bounding the common
prefix of the two representatives
from $x$. Use bad events with fixed
$x,M$ satisfying these conditions.
Discount a late allowable edge of
the $f$ ray beyond $M$. The old
excess via its prefix to a late
target of the corresponding $h$
tail tends to
$(f-h)(g_{i+1})-(f-h)(x)<\delta/3$.
Hence the output $h$ ray must use
the edit, and the retained $f$ ray
does as well. Their common prefix
now exceeds $M$ by uniqueness,
excluding the bad event. The
count gives probability zero.
Exchange ranks to exclude a
finite infimum.

\subsubsection*{Attaining intermediate values under A1}

Fix two sources and a launch threshold
$t$ from a deterministic countable dense
set avoiding all atoms of their finite
target differences. In a deterministic
forward wedge with eventual strict
opposite side colors define
$F=\min(T_x,t+T_y)$ using free
distances. Strictly winning paths
stay in their color back to the source,
since a weak improvement of a prefix
would contradict strict victory.
The staircase side colors are strict
eventually on any directional straddle
by directional convergence at the
sampled unique directions.
In a dyadic slab of columns $n$ to
$2n$, parity gives a simple dual path
of cross-color edges connecting the
two ends. Interior dual degrees are
even, the staircase sides have no
crossings, and each transverse end
has odd parity. This path has length
at least $n-O(1)$.

For a crossing $uv$ label $u$ the
earlier arrival and $v$ the later
one, in their respective colors.
Let $M_0$ be a large fixed cutoff
on the crossing price. Choose
\eqref{eq:discount} for tolerance
$\varepsilon$, with exceptional
price probability sufficiently small
as specified below. Use a fixed
large $L_0$ with
$\delta L_0/2>M_0$. On an eligible
crossing, at least half the last
$L_0$ edges on the winner to $u$
are allowable, and the prices in its
neighborhood of radius $L_0+3$ are
at most a fixed $M_2\ge M_0$.
Discount the allowable edges in
order. A rival path to $v$ using an
edited edge must reach its first
such edge through a vertex of the
original color of $u$. Its prefix
is unchanged and can be strictly
improved from that color, even after
the discounts. Thus so long as the
old color of $v$ still wins, its
arrival stays at the original $F(v)$,
as its own winning path was untouched.
After all discounts the route through
$u$ and the crossing reaches $v$
with time less than $F(v)$. The
first flip creates a site where the
difference is within $\varepsilon$
of $t$, since one discount changes
each source price by between
$-\varepsilon$ and zero. For a
fixed input, independent draws on
the allowable list meet all requested
discounts with probability at least
$\lambda^{L_0}$. Thus the sum of
success probabilities over the fixed
local masks is at least
$\lambda^{L_0}$, by considering the
mask at the first flip on that event.
Each fixed-mask experiment has the
input marginal law.

For clarity we justify a linear
number of eligible crossings.
Choose $M_0$ so
$8\PP(\omega>M_0)^{1/4}<1$.
A simple dual path union bound over
the slab excludes a quarter heavy
crossings on any path of length
$m\ge n/2$, with exponential
reliability. For a constant $D_0$
to be fixed, choose the exceptional
probability in \eqref{eq:discount}
so small that the simple-path count
for fewer than half allowable prices
at length $L_0$ is at most
$e^{-2D_0L_0}$ from each site.
Choose $L_0$ large, then $M_2$
so its local maximum test fails
with at most this same probability.
Partition into squares of side
$L_0$ and spoil a square if either
test fails at any site in its
unit enlargement. Its spoil
probability is at most
$C L_0^2e^{-2D_0L_0}\le e^{-D_0L_0}$.
A fixed number $b$ of residue classes
suffices for independence within
each class. The squares met by a
length-$m$ simple dual path are
connected for diagonal adjacency
and have number at most $C_0m/L_0$,
by cutting the path into pieces of
length $L_0$. A square can contain
at most $C_1L_0^2$ crossings. If a
quarter of the crossings meet bad
sites, some class contains at least
$m/(4C_1bL_0^2)$ different spoiled
squares in this connected set.
There are at most $Cn^2 C_2^j$
connected sets of $j$ squares by
doubling a spanning-tree traversal.
Summing over sets, their subsets,
and classes costs a polynomial
factor times
\[
 \exp\{(C_0\log(2C_2)-D_0/(4C_1b))m/L_0\}.
\]
Fix $D_0$ large enough before
choosing the allowable probability.
The bound is summable in $m\ge n/2$
with exponential accuracy for fixed
$L_0$. Thus at least half of the
crossings furnish eligible labels.

Restrict to input samples without
a passing site in a deterministic
slab enlargement. In a successful
output let $z$ be its passing site
there of least new arrival.
It arrives by $F(v)$ since $v$
passes. At least one source arrival
at $z$ decreased, and that new
arrival is at most $F(v)+\varepsilon$.
Its new minimizer uses an edited
edge. The unchanged prefix to the
first such edge costs at least
$F(v)-(L_0+1)M_2$, including launch, by the old
connection via $u$ to $v$. The
remaining simple path has bounded
old cost after adding at most
$L_0\varepsilon$ to restore the
discounts. Choose $a>0$ with
$8\sqrt{\PP(\omega\le a)}<1$.
Any sufficiently long simple path
of bounded old cost has at least
half its prices at most $a$.
A path count from the $O(n^2)$
possible centers therefore gives
length $O(\log n)$ outside error
$O(n^{-4})$, uniformly over output
experiments. Hence every successful
label is within $O(\log n)$ of the
first passing site of its output.
Summing the fixed-mask trials uses
at least $cn\lambda^{L_0}$ on each
good no-passing input and at most
$C(\log n)^2$ labels per output.
The probability of the no-passing
input with opposite sides is at
most $C(\log n)^2/n+O(n^{-4})$.
Sum on dyadic $n$ and intersect the
countable wedge, threshold and
tolerance tests. This proves
arbitrarily distant passing sites
for all such strict straddles.

At a jump with reward sides $a,b$
the normalized mixtures are
$P_c=\max(a,b+c)-\max(0,c)$.
The unboundedness just proved
supplies a witness pair with
$(a-b)(x)>c>(a-b)(y)$ for any
finite $c$. Its increment
$P_c(y)-P_c(x)=b(y)+c-a(x)$
identifies $c$ uniquely among all
mixtures, varying with unit slope
between the witness breakpoints
and constant outside. Bracket the
direction by successively closer
sampled directions, and approximate
the witness increment by the
countable thresholds. The passing
sites with diverging radii and
vanishing tolerances then have
only the desired boundary limit
by \eqref{eq:qual-mix} and compactness.
Insert a closed interval of positive
summable length at every jump in
the angular circle, use ordinary
angular length between insertions,
and traverse each inserted interval
by the extended shift line. Each
normalized mixture lies coordinatewise
between its two sides, so the
one-sided convergence from neighboring
angles gives continuity even at
accumulating insertions. Within an
insertion the witness calculation
gives injectivity and continuity
including pure endpoints.
Distinct base angles have distinct
forms. This gives a continuous
bijection from a compact circle
onto the vertex boundary and proves
Theorem~\ref{thm:visible}.

\part{Conditional quantitative results}

\section{Quantitative inputs and localization}\label{sec:quant}

In this and subsequent sections the edge law is iid with
a finite exponential moment. Write $a_0=\min\operatorname{supp}\nu$.
The mass at $a_0$ is below $1/2$ if $a_0=0$ and below the
oriented bond threshold if $a_0>0$. In any signed coordinate
chart use the forward slope $v$, $|v|\le1$, and set
\[
 Q_s=s^{1/3},\quad W_s=s^{2/3},\quad
 Y(z)=z_2-vz_1,\quad g(v)=\mu(1,v),\quad
 \ell_v(z)=z_1g(v)+Y(z)g'(v).
\]
A strip $[l,r]$ uses the bonds in those columns with both
vertical face edge sets omitted. Its distance is $\D_{[l,r]}$.
Write $\widetilde T$ and $\widetilde\D$ for the corresponding
costs with $\ell_v$ subtracted. Lengths used as columns are
integers unless explicitly rounded.

\begin{definition}[Passage estimates P]\label{ass:P}
Assume the following estimates of \cite{P}, in their lattice
version 2612.02098v1. Constants can absorb the uniform
comparability of their intrinsic units with $Q_s,W_s$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The shape and fluctuation bounds of Theorem A, (1.1)--(1.2),
the long low-cost simple-path exclusion (2.1), the prescribed
path upper tail (2.2), and the curvature and chart bounds
(23.16)--(23.17). Theorem A gives a $C^2$ norm off zero with
positive transverse curvature. By homogeneity and the lattice
symmetries the bound $0<c\le g''\le C$ extends from the chart
to a fixed enlargement. All tests using L keep their central
slopes in $[-1,1]$.
\item For bounded physical slopes, $0\le\D(a,b)-T(a,b)$
has an unscaled uniform stretched exponential tail for the
strip with faces through $a,b$, by Lemma 19.1. Use also
Lemma 19.2, (19.6)--(19.8), in a fixed time window of length
$8s$ and for separations $s$ to $4s$. With
\[
 C_v(l,d)=l\{g(v+d/l)-g(v)-g'(v)d/l\},
\]
the lower bound is for free costs and the upper for strip
costs at small relative slope $|d|/l$. In reduced units the
bounds differ from $(1\pm\epsilon)C_v(l,d)$ by at most
$C_\epsilon Q_s(1+Z+\log(2+|Y(a)|/W_s+|Y(b)|/W_s))^{C_\epsilon}$,
where $d=Y(b)-Y(a)$ and $Z$ has a uniform stretched
exponential tail. The offsets here are from a deterministic
reference line. Proposition 19.3, (19.12), gives the all-visit
finite-geodesic bound for deterministic endpoints in their
secant frame. For a strip of length $s$ we also use Corollary
20.4, (20.5), which bounds each fixed moment of the fractional
cover mass of crossings with a deterministic initial interval
and reduced cost budget. Section~\ref{sec:row} specifies its use.
\item Use Lemma 21.2, (21.4)--(21.5), for all walks with
the endpoint offset and reduced cost allowances in a band.
It controls offsets of all visits in the band, upper
reduced costs of subwalks there, and for $2\le M\le n$ the
oscillation of visits at column separation at most $2n/M$
in a band of length $n$. The modulus in units $W_n$ is
$CH M^{-\alpha}$ for some $\alpha>0$ with allowance $H$
and exceptional probability $Ce^{-cH}$. We use
Proposition 21.8 for strip crossings of length $n\ge Cm^2$
with endpoint and cost allowances $m^\gamma$ and joint
diameter at every column at most $m^{-2}W_n$. Outside
probability $Ce^{-cm^c}$ no such pair can be edge-disjoint.
\end{enumerate}
\end{definition}

\begin{definition}[Landscape limit L]\label{ass:L}
Assume the one-field convergence of \cite[Theorem A]{L}.
For every deterministic sequence of slopes $v=v_n\in[-1,1]$,
use
\[
 X_n(z)=\left(\frac{Y(z)}{a(v)W_n},\frac{z_1}{n}\right),\qquad
 K_n(X_n x,X_n y)=\frac{\ell_v(y-x)-T(x,y)}{b(v)Q_n}.
\]
The interpolated fields converge in distribution locally
uniformly on strictly increasing time pairs to the directed
landscape $\calL$ of \cite{DOV}. The units are continuous and
positive, with $b(v)=\tfrac12 g''(v)a(v)^2$. This is the
assertion with the lattice interpolation specified in
\cite{L}, conditional there on its \S7.1 estimates.
\end{definition}

All quantitative lattice statements below are conditional on
these estimates and the one-field limit. For each strip
application we first fix the ratio of scales and the deterministic
chart sequence. We use L on separated times for this sequence,
then let the lattice scale increase. When disjoint strips are
used jointly, independence comes from the original edge sets.

\begin{lemma}[Step straightness]\label{lem:steps}
Under P, from a given start, with probability $1-O_A(m_0^{-A})$
every free minimizer at step $m\ge m_0$ has displacement
$p_m$ satisfying $|p_m|\ge cm$ and
\[
 |\widehat p_m-e|\le C_A m^{-1/3}\log(2+m),
\]
where $e$ is its final direction. The same holds for every
ray, with $e$ its limiting direction. For any fixed forward
cone, the assertion of longitudinal advance at least $c_*m$
for the paths with direction in that cone has a stretched
exponential failure bound in $m_0$.
\end{lemma}
\begin{proof}
At dyadic $s$, use P(i) on the $O(s^4)$ pairs within $3s$
of the start. The shape error is at most
$CL^2s^{1/3}$ with failure $Cs^4e^{-L}$, increasing constants
in the parameter of (1.2). Long low-cost exclusion gives
cost at least $c_0s$ at steps in $[s,2s]$ except with
exponentially small probability. To each site within
$\delta s$ use a coordinate path of cost at most
$c_0s/2$ with exponentially small simultaneous failure,
by choosing $\delta$ sufficiently small and using (2.2).
This proves $|p_i|\ge cs$ for all such steps. For
$s\le i\le j\le2s$, additivity bounds the norm triangle
deficit for $p_i,p_j-p_i$ by $CL^2s^{1/3}$. Subtract the
support at $p_j$ from both terms. The deficit of the first
alone is at least $c|p_i||\widehat p_i-\widehat p_j|^2$,
by uniform curvature for nearby angles and strict
convexity and compactness for separated ones. The angular
error is thus $CLs^{-1/3}$. Sum the estimates through
dyadic blocks, stopping at the actual last step for finite
paths. For rays the directions are Cauchy. Choosing
$L=C_A\log(2+s)$ gives the stated failure bound after
summation. Choosing $L=s^\epsilon$, $0<\epsilon<1/3$,
gives the asserted forward-cone version.
\end{proof}

We give one scale count that will be used twice. Fix a line
before sampling, take columns $2^j$ for $j_0\le j\le J$,
and on a minimizing path record first visits $z_j$.
At the final column its actual endpoint may be used instead.
Write $A_j=|Y(z_j)|/W_{2^j}$. Suppose the global estimates
in a given application bound all $A_j$ by $L_0$, all needed
relative slopes by the margin of P(ii), and strip excesses
at the dyadic pairs by $(2^j)^{1/6}$ when the smaller column
is $2^j$. These are events in the original environment.
For $m=2^j$ let $U_j$ be the minimal integer allowance in
the P(ii) inequalities for the three pairs of columns
$m,2m,4m$, using \emph{strip} bounds on both sides.
It is measurable in the strip $[m,4m]$. Its tail is bounded
by that in P(ii), since the free lower bound implies the
strip lower bound. Within each residue class modulo three,
the $U_j$ are jointly independent.

For $u=Y(z_{j+1})-Y(z_j)$ and $h=Y(z_{j+2})-Y(z_{j+1})$,
free additivity bounds the two short strip costs by the long
strip cost plus $C m^{1/6}$. Subtract the tangent and apply
Jensen's inequality to $g(t)-ct^2/2$ with weights $1/3,2/3$.
Writing $A_\Sigma=A_j+A_{j+1}+A_{j+2}$, this gives
\begin{align*}
 \frac{c}{3m}(u-h/2)^2
 &\le C_v(m,u)+C_v(2m,h)-C_v(3m,u+h)\\
 &\le \frac{C\epsilon(u^2+h^2)}{m}
       +C_\epsilon Q_m(1+U_j+\log(2+A_\Sigma))^{C_\epsilon}.
\end{align*}
The middle offset differs from the interpolated chord
offset by $(2u-h)/3$. Take a square root and divide by
$W_{2m}$, using $W_m^2=mQ_m$. Taking $\epsilon$ small
and using that each fixed power of a logarithm is bounded by
an arbitrarily small linear term plus a constant gives
\begin{equation}\label{eq:contract}
 A_{j+1}\le \tfrac23 2^{-2/3}A_j+\tfrac13 2^{2/3}A_{j+2}
       +\gamma A_\Sigma+V_j,
 \qquad V_j=C_\gamma(1+U_j)^{C_\gamma}.
\end{equation}
The first two coefficients sum to less than one by strict
concavity of $x^{2/3}$ between 1 and 4. Choose $\gamma$
small, then $\rho<1$ sufficiently close to one. Apply
\eqref{eq:contract} at the index maximizing
$\rho^{|j-i|}A_j$. If it is interior, the sum of
the coefficients with the neighbor factors $1/\rho$
is strictly less than one. If it is at a boundary, use
$L_0$. In either case
\begin{equation}\label{eq:geometric}
 A_i\le C\left[
  (\rho^{i-j_0}+\rho^{J-i})L_0+
       \max_j\rho^{|j-i|} V_j\right].
\end{equation}
This scalar comparison works for all witnesses at once.

Here is the omission estimate, also valid with $V_j$
replaced by any fixed power of $1+V_j$ and with $\rho$
replaced by any fixed number in $(0,1)$. Let $F\ge2$,
$J-j_0\le C_0\log(2+F)$, and $L_0$ at most a fixed power
of $\log(2+F)$. Discard $O(\log\log(2+F))$ boundary
indices to make their contribution bounded. Choose $p>0$
small enough that $V_j^p$ has a uniform exponential moment.
By exponential Markov in the three independent classes,
with error $O_M(F^{-M})$ the sum $\sum_j V_j^p$ is at most
$C_M\log(2+F)$. Then for $H=(\log K)^B$, $K=2^k$,
\[
 \#\{i:\max_j\rho^{|j-i|}V_j>cH\}
 \le (cH)^{-p}\sum_{i,j}\rho^{p|j-i|}V_j^p
 \le C_M H^{-p}\log(2+F).
\]
For any $\tau>0$ this is at most $\tau\log_2 F/k$ by
first choosing $Bp>1$ and then choosing the fixed $k$
sufficiently large. An omitted endpoint spoils at most
two consecutive tests. This argument takes place before
any conditioning on successful tests.

\section{Free paths and simultaneous multiplicity}\label{sec:three}

\begin{theorem}\label{thm:three}
Assume P and L. For a fixed finite starting box and
$D,\eta>0$, the probability that three pairwise edge-disjoint
free minimizers run from the box to column $N$ within
$W_N(\log N)^D$ of $vN$ is at most $C N^{-1+\eta}$,
uniformly in $v\in[-1,1]$ and dyadic $N$. Endpoints are
free within their sets and need not be distinct.
For two deterministic boxes of bounded size with separation of
order $N$, the bound for three pairwise edge-disjoint minimizers
joining them is $C N^{-2+\eta}$.
On one event, in no direction are there three eventually
pairwise edge-disjoint rays anywhere in the lattice.
In particular there are at most two eventual-coincidence
classes of rays in every direction for atomless weights,
or for rays with one common consistent canonical path rule.
\end{theorem}

Dembin, Elboim and Peled \cite[Theorem 1.1]{DEP} give
quantified coalescence for nearby endpoints under
absolute continuity, an exponential moment and their
shape hypothesis. The test here concerns three free
paths with independent pairs of endpoints and admits
a much wider window at one end.

\begin{proof}
Fix $K=2^k\ge4$ and $H=(\log K)^B$. In a strip $[r,Kr]$
test for three pairwise edge-disjoint strip minimizers
for their own endpoints, with offsets at most $HW_r$
on the first face and $HW_{Kr}$ on the last. A simple strip
crossing uses its two faces only at its endpoints, since
every face vertex has degree one. Thus the tests in
successive strips are independent.

We first bound the probability of one test as $r\to\infty$
for fixed $K$. Use arbitrary deterministic slopes and take
subsequences on which the units converge. At scale $n=Kr$
the allowed endpoints are compact on times $1/K,1$.
P(ii) and a polynomial union give maximal strip excess
$o_{\PP}(Q_n)$ over all these endpoint pairs. The reduced
costs are tight in units $Q_n$ by P(ii). On success choose
a witnessing triple by countable enumeration. For P(iii)
take modulus parameter $M$ on dyadic values and enlarge
the allowance by $C\log(2+M)$. Summable failure bounds then
give a tight common coefficient for the bound on offsets,
upper subwalk reduced costs, and the modulus
$C(H_0+\log(2+M))M^{-\alpha}$ in full-strip units.
First-visit interpolation gives tight graphs in the
uniform topology. The largest dyadic $M$ shows that
every visit differs from the first-visit graph by
$o_{\PP}(W_n)$ at its column.

Use the first hits at a fixed separated partition of the
time interval. They are visited in path order. The sum of
free distances on the partition minus the free full
distance lies between zero and the strip excess, by the
triangle inequality and optimality. Subtracting the tangent
and using L shows that every limiting graph is a landscape
geodesic, by a countable dense family of partitions and
continuity.

To retain disjointness, for each rational closed
subband strictly inside the time interval include the
largest failing integer in P Proposition 21.8 plus one,
with the minimum allowed integer as default. These cutoffs
are tight by summing their tail bounds for integers with
$Cm^2$ at most the band length. Together with the fields,
graphs, tight cost and oscillation allowances and the success
indicator they give a tight countable product. Take a
subsequential almost sure representation, with the
indicator and integer cutoffs discrete. Path tests can be
retained by also attaching the sampled environments by
conditional laws. If two limiting paths agree on an
interval, choose a rational subband there. Extract each
crossing from the last left visit before its first right
visit to that right visit. It is a crossing in the
face-omitted band. One fixed integer $m$ above the eventual
cutoff covers both the endpoint and reduced cost bounds
in the band's units. For large $n$ the diameter of all
visits of the two crossings at each column is below
$m^{-2}W_{\rm band}$. The test forces a shared edge,
which is impossible. The overlap theorem and the exclusion
of singleton interior overlap in \cite[Lemmas 3.3
and 5.1]{Networks} now give disjointness throughout the
open time interval. In particular we have preserved
disjointness by a local test, even though it is not
a closed property of uniform graphs.

In time units of total duration one the initial window
has radius $C H K^{-2/3}$ and the final window radius
$C H$. To use closed-interval disjointness, trim both
times by $K^{-2}$ in the original time units. The uniform
parabolic bound of \cite[Theorem 2.5]{Networks} implies
that all such paths move away from their endpoint chord
by at most $K^{-1}(\log K)^{C_B}$ at the trimmed times,
with superpolynomially small failure in $K$. Indeed at
distance $d=K^{-2}$ from an endpoint, if $z$ is the
position and $z_*$ its chord value, the parabolic deficit
is $t|z-z_*|^2/[d(t-d)]$, with $t=1-1/K$. By additivity
it is bounded by the sum of three absolute parabolically
centered landscape values. On the uniform-bound event
this is at most $(\log K)^{C_B}(1+\log(2+|z|))^{C_B}$.
Absorbing the logarithm first bounds $|z|$ by a
polylogarithm, then gives the asserted displacement.
The chord motion is $O(HK^{-2})$. Theorem~6.1 of
\cite{ASV} bounds the continuum probability for initial
radius $x$ and final radius $y\ge1$ by
$C_\zeta x^{3/2-\zeta}y^3$. After enlarging the windows
and rescaling the trimmed duration, this is
$K^{-1+2\zeta/3}(\log K)^{O_B(1)}$. The subsequence
argument along deterministic slopes chosen near the
supremal test probability therefore gives, for every
$\beta<1$ and all sufficiently large fixed $K$,
a bound $K^{-\beta}$ for all $r\ge r_*(K,\beta)$.
No rate for this cutoff is needed.

For the lattice iteration put $N=2^J$ and
$j_0=\lceil\epsilon J\rceil$ with $\epsilon>0$.
With failure $O_M(N^{-M})$ all candidate paths have
length at most $CN$ by P(i), and lie in a deterministic
box of that radius. Apply Lemma~\ref{lem:steps} to
all starts in that box, from step scale $c2^{j_0/6}$,
using sufficiently large error power. At every visit to
column $R=2^j\ge 2^{j_0}$ the step is comparable to $R$,
by forward advance, and the offset is bounded by
\[
 C\{1+W_R\log N+RN^{-1/3}(\log N)^D\}.
\]
This supplies the logarithmic bound and small relative
slopes in \eqref{eq:geometric}. Strip excesses at the
dyadic pairs are covered by P(ii) and a polynomial union
with allowance $R^{1/6}$. Two visits to a column $R<N$
cannot be separated by $R^{1/6}$ or more steps. Apply
Lemma~\ref{lem:steps} from the earlier visit to the terminal,
whose forward separation is at least $N/2$. It would force
positive advance at the later visit. At the final column
apply the same argument backwards from the actual endpoint.
Thus horizontal returns cannot consume the spare half
of an offset allowance $HW_R$.

Test successive strips at spacing $k$ in the retained
dyadic indices, after the logarithmic trimming in
\eqref{eq:geometric}. There are
$m=((1-\epsilon)J-O(\log J))/k+O(1)$ such strips.
If a free triple exists, all but $2\tau J/k$ tests pass
outside the stated error. In each successful strip use
the last-left to first-right cut. Free optimality implies
strip optimality for its own endpoints, and the return
bound places the left endpoint in the allowed window.
Consequently a union over deterministic subsets of
successes costs at most
\[
 O(N^{-M})+2^mK^{-\beta(m-2\tau J/k)}.
\]
Choose $\beta$ close to one, $\epsilon,\tau$ small, and
then $k$ large so the loss $(1-\epsilon)/k$ and all other
losses fit in $\eta$. Only then send $N$ to infinity.
For two bounded boxes, choose a signed chart from the
deterministic separation vector in which the longitudinal gap
is comparable to $N$. Use the scales from each end in its
outward frame, stopping at the largest dyadic scale at most one
third of the gap. Use the first contact there as the upper
boundary in \eqref{eq:geometric}. The coarse offset bound holds
at this contact by Lemma~\ref{lem:steps}, since all endpoint
secants differ from the separation vector in angle by $O(1/N)$.
Thus each side retains the same number of tests up to $O(1)$.
The two collections have disjoint bonds, with a middle gap.
Sum over a pair of deterministic successful subsets, one from
each end, and add the probability of the preliminary failures
once. Taking the loss on each side smaller than $\eta/2$
gives the squared bound.

From any fixed box, Lemma~\ref{lem:steps} allows a union
over $O(N^{1/3})$ deterministic slopes of mesh $N^{-1/3}$
in finitely many signed charts. Every ray crosses the
terminal column and all visits fit a window as in the
theorem with $D>1$. The finite covering event has
probability $O(N^{-2/3+\eta})$ and is summable at dyadic
$N$ for small $\eta$. Countably many boxes suffice for
arbitrary tail starts.

For ties one may compare finite paths by cost, then length,
then lexicographic edge-presence bits in a fixed total
order of bonds. There are finitely many candidates below
a fixed cost from any fixed vertex by P(i) and summability.
A better subpath can be substituted. If the substitution
creates a loop, erasing it improves cost or length.
Otherwise the common outside edges preserve the ordering.
Thus the rule is consistent. Unique paths in the atomless
case are also consistent. Two rays with consistent
subpaths and infinitely many common vertices have the
same eventual ordered tail, by coincidence between a
common vertex and arbitrarily late common vertices.
Hence three distinct classes have three eventually
edge-disjoint representatives. For arbitrary tied rays
the assertion is the edge-disjointness exclusion.
\end{proof}

\section{Prediction after observing passage times}\label{sec:predict}

For a fixed source let $T_b=T(0,(N,b))$, $|b|\le N$.
A predictor has an independent seed. At stage $j$ it
chooses a new height and an interval $I_j$ of prescribed
width $w_j\ge1$, using only the seed and the earlier exact
observations. The new height is at distance at least $d_j$
from all earlier heights. Put $s_1=Q_N$ and
$s_j=\min(Q_N,\sqrt{d_j})$.

\begin{theorem}\label{thm:predict}
Assume P and L. For a fixed number $m$ of observations and
every $\eta>0$,
\begin{equation}\label{eq:adaptive}
 \PP(T_{b_j}\in I_j\text{ for }1\le j\le m)
 \le C_{m,\eta}N^\eta\prod_{j=1}^m\min(1,w_j/s_j).
\end{equation}
For a single remaining site $b$, suppose the data are the
seed and any prescribed subset of the row times at heights
at distance at least $d$ from $b$. Put $s=\min(Q_N,\sqrt d)$,
or $s=Q_N$ for no earlier data. If $F=s/w\ge2$, a
data-measurable event $E$ and a data-measurable interval
$I$ of width $w\ge1$ satisfy
\begin{equation}\label{eq:weighted}
 \PP(E,T_b\in I)
 \le C_\eta F^{-1+\eta}\PP(E)+C_{\eta,M}F^{-M}
 \qquad(M>0).
\end{equation}
The event-weighted bound permits exceptional data. For example,
if $\mathcal D$ is the data sigma-field and
$p=C_\eta F^{-1+\eta}$, then
\[
 \EE\big[(\PP(T_b\in I\mid\mathcal D)-p)_+\big]
 \le C_{\eta,M}F^{-M}.
\]
This follows by taking $E$ to be the data event on which the
conditional probability exceeds $p$.
\end{theorem}

\subsection{The distribution of a common displacement}

Call a map on a real vector equivariant if adding a constant
to all its entries adds that constant to its output.
Consider the parabolic Airy top line $A_1$ and its values
on any finite list in $[-H,H]$, $H\ge1$. For any Borel
equivariant map $\Phi$ and interval $I$,
\begin{equation}\label{eq:airy}
 \PP(\Phi(A_1)\in I)\le C(1+H)|I|.
\end{equation}
We use variance-two Brownian Gibbs resampling
\cite[Theorem 2.14]{DZ} and the stationary
one-point law of $A_1(z)+z^2$ with finite first moment
\cite[Theorem 2.9]{Networks}.

For the proof take $a=-H-1$, $b=H+1$ and let $f$ be
one on the plateau $[-H,H]$, taper linearly to zero on
the two unit flanks and vanish outside $[a,b]$. The free
bridge $B$ with the given endpoints has coordinate
\[
 X=\tfrac12\{B(a+1)-B(a)+B(b-1)-B(b)\}.
\]
Its chord cancels. The bridge covariance shows that $X$
is standard normal, with $\operatorname{Cov}(B(z),X)=f(z)$,
so it is independent of $B-Xf$. Given the exterior, the
lower lines and this residual, the Gibbs order condition
truncates $X$ from below at a possibly random $h$.
The conditional density is bounded by
$\phi(\max(0,h))/\overline\Phi(h)=\EE[X_+\mid X>h]$,
where $\phi$ and $\overline\Phi$ are the standard normal
density and upper tail. Equivariance makes the statistic
$X$ plus a constant on the plateau. Integrating the
density bound in the actual Airy law costs at most
$\EE_{\rm Airy}X_+\le 2H+1+C$. The quadratic contributes
$2H+1$, and the stationary one-point first moment bounds
the remaining four terms. This proves \eqref{eq:airy}.
A deterministic profile and a sign change preserve the
bound. Time durations bounded above and away from zero
give uniform conversion constants by landscape scaling.

Fix $K=2^k\ge4$, $R=Kr$, and take a deterministic lattice
start $x_r$ nearest the reference line on column $r$.
In the strip $[r,R]$ the reduced row to column $R$, with
$|Y(z)|\le HW_R$, divided by $Q_R$, has the following
uniform property. For all equivariant $D$-Lipschitz
statistics in the supremum norm, its probability of
falling in an interval of length $u$ has limsup at most
$C(1+H)u$ as $r\to\infty$, uniformly in locations of the
intervals and the statistics. Indeed L couples the free
row with its limiting Airy row uniformly on the fixed
scaled compact set with error tending to zero in
probability. Use P(ii) to compare strip and free costs
over the allowed pairs. The strip excess divided by
$Q_R$ tends uniformly to zero in probability by a
polynomial union. The limiting Airy curve is evaluated
at the actual lattice arguments with the spatial and
vertical conversions of L, whose ratios are uniformly
bounded. Apply \eqref{eq:airy} after enlarging the interval
by the Lipschitz constant times the coupling error and
then send this enlargement to zero. This reasoning works
along any sequence of deterministic slopes, statistics
and intervals. It supplies a uniform large-$r$ bound,
without requiring total variation convergence of the
lattice row.

\subsection{Exterior-priced profiles}

We describe a form of the strip comparison used also for
directional prediction. The hidden start is now $(0,0)$,
and the destination set on column $N$ is either the one
site on its secant, or all sites with
$|Y(y)|\le C W_N(\log(2+N))^{C_0}$ for a fixed $C_0$.
In the latter case take $F=N$. In the one-site case let
$F\ge2$ be an error parameter, with $S/w^3\le C F^{C_1}$
for a fixed $C_1$ in both cases. The dyadic outer depth
$S$ satisfies $S\le N/8$. Put $l_F=\log(2+F)$ and
let the private edge set consist of edges with both
endpoints in
\begin{equation}\label{eq:tube}
 0\le z_1\le S,\qquad |Y(z)|\le W_S l_F^{C_*}.
\end{equation}
Here $C_*$ is a sufficiently large fixed confinement
power. Let $\mathcal E$ denote the exterior edges
and independent seed.

\begin{proposition}\label{prop:priced}
Assume P and L. Fix the Lipschitz bound $D$. There is a
common event $G$ with $\PP(G^c)=O_{\eta,M}(F^{-M})$ such
that any exterior-measurable choice of an equivariant
$D$-Lipschitz statistic of the terminal row and interval of
width $w\ge1$ satisfies
\begin{equation}\label{eq:priced}
 \PP(G,\ \Phi((T(0,y))_y)\in I\mid\mathcal E)
 \le \min\{1,C_{\eta,M} F^\eta w/S^{1/3}\}.
\end{equation}
When $S/w^3\le C F^{3}$, the exponent loss can equivalently
be expressed in terms of $S/w^3$ if $l_F$ is bounded by
a fixed power of $\log(2+S/w^3)$.
\end{proposition}

\begin{proof}
We only need scales with $w\le S^{1/3}$. Let
$r_0=2^{j_0}$ be the dyadic rounding up of $w^3 l_F^P$
with $P$ a sufficiently large fixed power, and let
$2^J=4S$. If there are too few scales the bound below
uses zero trials. For $r=2^i$ and $R=Kr\le S$, let
$I_R$ be the face sites with $|Y(z)|\le H W_R$,
where $H=(\log K)^B$. Form the approximate reduced row
\begin{equation}\label{eq:minplus}
 U_{r,R}(y)=\min_{z\in I_R}\left\{
 \widetilde\D^{\rm tube}_{[r,R]}(x_r,z)
       +\widetilde\D_{[R,N]}(z,y)\right\}.
\end{equation}
The superscript confines the first strip to the private tube.
Deterministic connecting paths exist there for large $F$
at fixed $K$, by rounding the chord on interior columns
and making the short vertical joins there. Use a fixed finite default for a row or matrix
if its own defining graph test fails.

Here are simultaneous preliminary estimates, each with
failure $O_M(F^{-M})$. For the single destination,
P (19.12) applied on the $O(\log F)$ dyadic bands gives
$A_i\le l_F^{C}$ for all first visits. For the full row,
apply the proof of Lemma~\ref{lem:steps} from the one
start, with parameter $C_M\log(2+N+s)$ at step scale $s$.
From the logarithmic cutoff this still gives a vanishing
angle error. A visit at column $u\ge r_0$ has step
comparable to $u$ and the terminal angular error from
the reference slope contributes at most
$C(u/N)^{1/3}l_N^{C_0}$ in units $W_u$.
This bounds all $A_i$ by a fixed logarithmic power.
The required dyadic comparisons and connections from
$2r$ to $R$ and $R$ to $N$ have bounded physical slope.
For the local comparisons the relative slope is small
by the choice of $P$. Use P(ii) with strip excess
allowance $u^{1/6}$ for starting depth $u$.
There are at most $C_K(uF)^C$ pairs at that depth for
a polynomial constant $C$, since in the one-site case
the far endpoint is fixed and in the row case $F=N$.
Summing the resulting stretched exponential errors
over dyadic $u\ge r_0$ gives the stated failure.
The initial reduced costs to all possible $z_{j_0}$
and $x_{r_0}$ have absolute bound $Q_{r_0}l_F^C$ by
one P(ii) window estimate from the origin. In particular
the cost of this union does not grow with a possibly
large $w$.

For the first strip in \eqref{eq:minplus}, P(ii) from
$x_r$ to all $z\in I_R$ gives an upper reduced bound
$C Q_R(1+H+Z)^C$. By P(iii) with $M=2$ and allowance
a sufficiently large power of $l_F$, every such optimizer
stays in \eqref{eq:tube} with the required reliability
over all tested strips. The exponent $C_*$ depends only
on this confinement. This also couples an individually
confined strip row to the usual strip row with error
probability $o(1)$ at fixed $K$ as $F\to\infty$.

Apply \eqref{eq:geometric} to the first visits.
By P(ii), the adjacent centered strip costs and those
between the actual visits are bounded in absolute reduced
units by $C Q_{2^j}(1+V_j+A_j+A_{j+1})^C$, using the
last triple for the last adjacent pair. The corresponding
free lower bounds lose at most $(2^j)^{1/6}$. Add centered
strips to bound $[\widetilde T(0,x_r)]_+$, and add the
actual successive leg costs for the lower bound on
$\widetilde T(0,z_{i+1})$. The same centered-to-visit
bound applies to $\widetilde\D_{[r,2r]}(x_r,z_{i+1})$.
Thus each of these three costs, in units $Q_r$ and
using the indicated side for the first two, and
$A_{i+k}$ are bounded by
\begin{equation}\label{eq:priceprop}
 C\left[1+\max_{t\in\{i,i+k\}}
   \left((\lambda^{t-j_0}+\lambda^{J-t})l_F^C
           +\max_j \lambda^{|t-j|}(1+V_j)^C\right)\right]
\end{equation}
for some $\lambda<1$. To check propagation, the leg
sum in units $Q_r$ carries the weights $2^{-(i-j)/3}$.
Use one half of each exponent to propagate the maximum
in \eqref{eq:geometric}, by
$2^{-(i-j)/6}\rho^{|j-h|}\le\lambda^{|i-h|}$ for
$j\le i$, and sum the other half geometrically.
The same calculation propagates the two boundary
bounds and the errors $(2^j)^{1/6}$. All constants
precede the choice of $K$.

Trim $O(\log l_F)$ indices at both ends. If the maxima
in \eqref{eq:priceprop} are at most $cH$ for sufficiently
small $c>0$, then $z_{i+k}\in I_R$. Prefixing each
candidate in \eqref{eq:minplus} by a minimizer to $x_r$
gives the lower estimate on $U_{r,R}$. For the upper
estimate join $x_r$ to $z_{i+1}$ then to $z_{i+k}$ and
on to $y$ using the three respective strip costs.
The latter two free costs add to the actual optimal suffix
cost, with total strip excess at most
$(2r)^{1/6}+R^{1/6}=o(Q_r)$ at fixed $K$. Confinement
provides equality for the first-strip minimum, so the
competitor used to upper bound that minimum need not
be confined. Linearity cancels the tangent along the
joined displacements. We obtain the simultaneous estimate
\[
 \max_y|U_{r,R}(y)-\widetilde T(0,y)|\le C H^C Q_r .
\]
Use the omission estimate following \eqref{eq:geometric}
with the powers and weights of \eqref{eq:priceprop}.
In a consecutive sequence of $q$ disjoint trials, all
but $b_0\le 2\tau\log_2 F/k$ satisfy this comparison
on one event $G$ of the required probability.

For a given test let $\mathcal F_i$ consist of the seed
and all edges except the deterministic current confined
strip. It includes $\mathcal E$. The two strips omit both
vertical face edge sets, so the remainder matrix
in \eqref{eq:minplus} is measurable there. With that
matrix fixed, the min-plus map of the first row is
equivariant and sup-norm nonexpansive. Restore
$\ell_v(y)$ and apply the chosen statistic, scaling the
input and output by $Q_R$. The interval enlarged for
the comparison has scaled width
\[
 (w+2CDH^C Q_r)/Q_R\le (1+2CDH^C)K^{-1/3}.
\]
The confined first row is independent of $\mathcal F_i$.
Its law is compared with the ordinary strip row using a
fresh completion, so the comparison is uniform in the
fixed matrix and does not condition on the actual missing
edges. By \eqref{eq:airy} and the strip limit, for any
$\beta<1/3$ the conditional test probability is at most
$K^{-\beta}$, first choosing sufficiently large fixed $K$,
then sufficiently large $F$.

Order trials from large to small radii. Earlier tests
are measurable in the complement of the current tested
edges. For each deterministic subset, condition on that
complement for the smallest scale, then repeat.
The conditional probability that all tests of a subset
of size $j$ succeed is at most $K^{-\beta j}$.
A hit on $G$ requires $q-b_0$ such successes, giving
the bound
\[
 p_F=\min\{1,2^q K^{-\beta(q-b_0)}\}.
\]
This is a joint-event bound with $G$ inside the
conditional probability. We never condition on the
omissions. The trial count and cutoff give
\[
 q=k^{-1}\log_2(S/w^3)+O(1+\log l_F)
\]
when the interval of usable scales is nonempty. With
zero trials use the corresponding lower bound with
truncation at zero. Taking $\beta$ sufficiently close
to $1/3$, $\tau$ small and $k$ large gives
$p_F\le C_{\eta,M}F^\eta w/S^{1/3}$.
For the last assertion take the same comparison with
the loss measured against $\log(2+S/w^3)$, using the
stated logarithmic relation. This proves \eqref{eq:priced}.
\end{proof}

\subsection{Exact recovery and adaptation}

To prove \eqref{eq:weighted}, reverse the chart so the
predicted height is the hidden start and the original
source is the terminal on its secant. Put
$S\asymp c s^3/l_F^{B_0}$ by dyadic rounding. First
fix the confinement power $C_*$ and the constants of the
forward cone test. Choose $B_0$ with $2B_0/3>C_*$,
increasing it below to control the guard error, and choose
$c$ small enough to allow the guard depth. Uniformly for
large $F$, the number of dyadic scales between the inner cutoff
of Proposition~\ref{prop:priced} and $S$ is of order $\log F$,
since $S/w^3\asymp cF^3/l_F^{B_0}$. Moreover
$W_S l_F^{C_*}/d\le C l_F^{C_*-2B_0/3}$ because $s^2\le d$.
We show that all the other
row distances can be computed in the graph with the
private edges deleted, with error $O_M(F^{-M})$ in
probability of exact agreement.

A start at vertical separation $D'\ge d$ from the hidden
start has angular secant within a fixed forward cone.
The reference offset changes by at most $2m$ in $m$
steps. Up to step $\epsilon D'$ this precludes intrusion
for small fixed $\epsilon$. At later steps the
stretched exponential version of Lemma~\ref{lem:steps}
forces advance $c_*m$, so intrusion would give
$m\le S/c_*$. Fix $C_1>2/(\epsilon c_*)$.
Starts with $D'>C_1S$ can therefore all be
excluded, at total error at most $C\sum_{D'>C_1 S}
e^{-c(D')^\alpha}$. For the $O(S)$ remaining starts
impose advance from step $\lceil\epsilon d\rceil$ on,
at cost $C(1+S)e^{-cd^\alpha}$. These errors are
$O_M(F^{-M})$ since $s\ge F$, $d\ge s^2$ and
$S\asymp s^3/l_F^{B_0}$.

If there remain upper starts, take a guard optimizer
from height $\lfloor d/2\rfloor$ above the hidden start
to the common terminal. It is in the original chart.
Take $T_*=\lceil C_2 S\rceil$ with
$C_2>\max(2/c_*,\epsilon C_1+2)$ and $T_*\le N/8$.
The guard's own chord at column $u$ has offset
$\lfloor d/2\rfloor(1-u/N)$ from the reference.
P (19.12) on dyadic bands counted down from $T_*$
puts all its visits at positive columns up to its first
hit of $T_*$ within $d/16$ of that chord. The failure
is at most $Ce^{-c(d/W_{T_*})^\alpha}$ by geometric
summation. Here $d/W_{T_*}\ge c l_F^{2B_0/3}$
uniformly, so one fixed large $B_0$ makes the failure
$O_M(F^{-M})$ for every $M$.
At nonpositive columns the guard can only be in its
first $\epsilon d+O(1)$ steps by the advance estimate.
Thus the prefix lies in the band $d/4<Y<3d/4$,
including returns. After the hit at $T_*$ the advance
bound precludes returning to the private tube. Extend
the guard prefix backwards horizontally to column
$-\lceil2\epsilon d\rceil-2$. The extended walk
contains a simple crosscut to column $T_*$ with
interior strictly between the two boundaries.

An optimizer from a remaining upper start, up to a
first intrusion if there is one, stays strictly between
these columns by the step and advance bounds. It starts
above the guard band and would reach below it.
Planarity forces intersection with the crosscut at a
vertex. The artificial extension cannot supply it,
since its columns are nonpositive and the early steps
of the upper path remain too high. Replace the suffix
from the intersection by the guard suffix, which has
the same optimal cost and avoids the private edges.
Loop removal gives an avoiding optimizer. Use the
reflected guard for lower starts. This proves exact
distance recovery simultaneously and uses only
existence of avoiding optimizers at ties.
With no observations this recovery step is unnecessary.

Run the event and interval rule on the deletion
copies, defining defaults on failure. On the agreement
event the copies give exactly the original rule.
Apply Proposition~\ref{prop:priced} and integrate with
the event indicator, charging failure once.
Since $w/S^{1/3}\asymp F^{-1}l_F^{B_0/3}$, absorbing
logarithms proves \eqref{eq:weighted}.

For the adaptive product use the consequence of
\eqref{eq:weighted} with coefficient
$C_\epsilon N^\epsilon\min(1,w/s)$ and additive error
$O_M(N^{-M})$. Indeed it is trivial if $s/w\le N^{\epsilon/2}$.
Otherwise use sufficiently large error power in
\eqref{eq:weighted}. For a prospective stage-$j$ site
$b$, simulate the history from the seed and the true
row values at distances at least $d_j$ from $b$,
aborting before a prohibited query. Surviving histories
on which the previous hits occurred and the next site
is $b$ agree exactly with the true event of that
description, since a true selection of $b$ satisfies the
separation rule. The announced interval on this event
is measurable in those distant data. The events for
different $b$ are disjoint and their probabilities sum
to at most the probability of previous successes.
Summing the bound over $b$ multiplies only the
additive error by $2N+1$. The first stage is handled
by conditioning on the seed. Iterate with loss smaller
than $\eta/m$ at each stage and $M>m/3+3$, using that
the product is at least $N^{-m/3}$. This proves
Theorem~\ref{thm:predict}.

\subsection{Matching probabilities for fixed sites}

For $Y_b=T_b-\mu(N,b)$, P(i) gives $\EE|Y_b|\le C Q_N$,
and
\begin{equation}\label{eq:firstmom}
 \EE|Y_b-Y_{b'}|\le C\min(Q_N,\sqrt{|b-b'|}).
\end{equation}
To verify the improvement, put $d'=|b-b'|$ and suppose
$R=\lceil(d')^{3/2}\rceil\le N/4$ with $d'$ large.
From $u=(N,b)$ use its reverse secant and take a contact
$z$ at depth $R$ on a minimizer to zero. Its absolute
offset is $A W_R$, with $A$ of uniform stretched
exponential tail by P (19.12). The upper comparison
for $T(u',0)-T(u,0)$ is $T(u',z)-T(u,z)$.
On $A\le cR^{1/3}$ for small $c$, use the same P(ii)
window for both short chords. The right side is at
most $\ell_v(u-u')+C Q_R(1+A+Z)^C$.
The full norm difference has the same tangent term up
to $O((d')^2/N)=O(\sqrt{d'})$.
On the complement use
$|Y_b-Y_{b'}|\le T(u,u')+Cd'$ and the second moment
of the prescribed vertical path, and apply Cauchy--Schwarz.
Exchange the roles for the other sign.
For $R>N/4$ use P(i) twice, and for bounded $d'$
use the vertical comparison directly. This proves
\eqref{eq:firstmom}.

For fixed distinct sites and fixed widths, order the
sites by nondecreasing width and give each noninitial
site a closest earlier parent. Define $s_j$ by these
distances. By Markov's inequality and
\eqref{eq:firstmom}, a joint event of probability at
least $1/2$ confines the first centered time and every
centered child-parent difference to intervals of radii
$C_m s_j$. Partition each time coordinate into bins
of length $w_j$. Given the parent bin, the child on
this event lies in an interval of length at most
$w_{\rm parent}+2C_m s_j$ and hence meets at most
$C_m'(1+s_j/w_j)$ bins. The first coordinate has the
same bound. Some deterministic box has mass at least
$c_m\prod_j\min(1,w_j/s_j)$. This makes the exponent
in \eqref{eq:adaptive} near-sharp for this supremum
over boxes. For a single remaining site subtract its
closest observed time plus the deterministic norm
correction, or just the norm at full scale.
Equation \eqref{eq:firstmom} and the same interval
partition give an attainable averaged probability
$c\min(1,w/s)$ by an observation-dependent translate
of a deterministic bin.

\section{Exact changes of directional profiles}\label{sec:row}

Use the translation-covariant canonical rule of
Theorem~\ref{thm:three}, with lexicographic order of the
lower bond endpoint and then the axis. Use this physical order
in every signed chart. By \cite[Corollary 20.4]{P}, in a strip of length
$s$ the crossings with initial interval of length
$H W_s$ and reduced cost at most $H Q_s$ have a
fractional vertex cover whose minimum mass has each
fixed $p$-moment bounded by $C_p(1+H)^{3p}$.
A cover gives nonnegative vertex weights with sum at
least one on every crossing. We use finite containing
graphs, on which an optimum is measurable by choosing
a deterministic basic solution.

\subsection{Moving rays and fixed-direction stabilization}

For starts in a compact scaled window and directions
in a bounded local slope window at scale $n$, the first
contacts at distances of order $2^j n$ have offsets
from their own directional lines bounded by
$C(1+j)^C W_{2^j n}$ with a tight common coefficient
of stretched exponential tail, outside an event of
arbitrarily small inverse polynomial probability in $n$.
Here is the derivation. At distances $R,2R$ from a
starting column apply P(ii) to the two equal legs and
the full chord, with a deterministic reference line.
At $R=2^j n$ use $O(1+2^{j/3})$ grid slopes of mesh
$R^{-1/3}$ and a bounded number of time windows for
all start columns. The initial offsets cost $O(W_R)$
and the grid error is $O(W_R)$ on both legs.
Summing the stretched exponential tails across the
grid and $j$ gives allowances $H(1+j)^C$ where $H$
has a uniform stretched exponential tail. For signed
leg increments $p,q$ the Jensen deficit is at least
$c(p-q)^2/R$ and is bounded above by
\[
 C\epsilon(p^2+q^2)/R+
 C_\epsilon Q_R[1+H(1+j)^C+\log(2+A_j+A_{j+1})]^{C_\epsilon},
\]
where $A_j$ denote offsets from the ray's own line
in $W_R$ units. The small relative slopes follow from
Lemma~\ref{lem:steps} with a polynomial union over
starts. Use $p=(p+q)/2+(p-q)/2$, take square roots
and absorb small linear terms as in \eqref{eq:contract}.
The resulting recursion is
$A_j\le\rho A_{j+1}+C[H(1+j)]^{C'}$ with
$2^{-1/3}<\rho<1$. The terminal term vanishes when
iterating to infinity by the preliminary bound
$C\log(2+2^j n)$ of Lemma~\ref{lem:steps}. This
proves the estimate uniformly starting at each $j$.

For all visits on a bounded time interval take a farther
such contact at a sufficiently large fixed multiple
of $n$. Forward advance from the initial sites makes
all relevant visits occur before it. A cone cutoff
$n^{1/6}$ can be used with a polynomial union. P(ii)
bounds the cost to that contact and P(iii) on the
enclosing columns bounds offsets and upper subwalk
costs. Use deterministic integer allowance levels
with summable errors for random polynomial allowances,
and a $C\log(2+M)$ enlargement at dyadic modulus
parameters. As in Section~\ref{sec:three}, precompact
first-hit graphs then describe all visits. A backwards
displacement of $d$ has reduced cost at least
$g(v)d-|g'(v)|O_{\PP}(W_n)$, so the subcost bound
excludes macroscopic reversals. Finite free geodesics
between compact scaled windows with separated times
obey the same compactness by P(ii)--(iii) and by
using the cone test from both endpoints to confine
visits beyond the terminal columns to $o(W_n)$ steps.

Use the product representation of
Section~\ref{sec:three} with integer exhaustions of
space and times and the cutoffs in all rational contact
bands. Geodesicity follows from L and additivity on
finite partitions. The dyadic estimates identify the
limiting slope for moving rays by existence of the
continuum direction \cite[Theorem 2.5(i)]{BSS}.
If convergent paths agree on an open band in the
limit, they meet there eventually. Indeed the joint
diameter of all visits on a smaller rational band
vanishes in scaled units. Cut each path from its last
left-face visit before its first right-face visit to that
right-face visit. The piece uses no vertical face bonds.
For the band's actual length $s$, choose one fixed integer
$m$ above the represented cutoff and large enough that
$m^\gamma W_s$ and $m^\gamma Q_s$ cover the endpoint offsets
and reduced subwalk costs. The all-visit modulus ensures
that the joint diameter is eventually at most $m^{-2}W_s$
on every column, including the two faces. Now $s\ge Cm^2$
eventually, so Proposition 21.8 of P gives a shared edge.
The same test works for all pairs in a family with vanishing
joint diameter. The random bounds are recorded before
selecting any paths.

At a deterministic direction take prefix limits of
canonical paths to deterministic targets escaping in that
direction. Lemma~\ref{lem:steps} identifies the direction
of every limit, giving a ray at each start. Now consider
all rays of that direction from a finite set of starts.
Their contacts at a distant column
are tight in scaled space by the estimate just proved.
On a compact terminal interval, their limiting
prefixes are landscape geodesics from one fixed point
at time zero. These have a positive common initial
segment. To see this, bracket the interval by two
deterministic outer endpoints. Rescale the duration
one to $T$ and space by $T^{2/3}$. The two outer
velocities tend to zero. By \cite[Corollary 3.15]{RV},
in one landscape the outer geodesics eventually agree
for a positive initial time. Scaling back in law
gives positive common length almost surely. Uniqueness
of the deterministic outer paths squeezes the
intermediate ones by planarity and exchange at a meeting.

Apply the exact meeting test on three separated rational
bands in the common segment. With probability arbitrarily
near one as the longitudinal scale grows, all pairs of
lattice prefixes meet on each band. Take a fixed reference
pair and the finite graph of all its free optimizers,
directed in their traversal sense. Each arc is tight
for distance from the reference start. Give split
vertices in the middle band capacity one and all
other arcs and vertices capacity two. Integral flow
of size two would decompose into two optimizers
disjoint in the band, after loop removal, contradicting
the meeting test. A minimum cut gives a single
mandatory vertex. Substituting any other prefix
between its first- and third-band meetings with a
reference optimizer gives an optimal walk for the
reference pair. Its loop erasure contains the mandatory
vertex. Since the retained exterior segments cannot
reach it by exclusion of macroscopic reversals, the
other prefix contains it. This works at zero times.

For each lower distance the probability of a common
vertex beyond it is one, by letting the compact-window
tails and the failure probabilities tend to zero.
Thus there are common vertices arbitrarily far out.
If a fixed such vertex were avoided by finite
minimizers to escaping targets with directions tending
to the prescribed one, a prefix limit would be a ray
in that direction avoiding it, by
Lemma~\ref{lem:steps}. Hence relative costs stabilize
exactly along all such target sequences. The
normalized profile $h_w$ at a prescribed slope is
intrinsic. It is locally constant on any finite test
set among nearby sampled directions, by the same
common-vertex test. Canonical rays are unique among
canonical rays in each prescribed direction and their
family coalesces. Take a countable simultaneous
event including deterministic endpoints and guards.

At one root these canonical rays form a planar
tree. The directions using a given vertex are a
cyclic interval in the sample. For any finite
witness, truncate beyond every split and order the
leaves around a large circle by disjoint directional
cones. The leaves descended from one edge are
consecutive by planar separation. If a backward
guard at each of several starts misses $u$, then
the forward directions for which all starts use $u$
are a linear interval. Subtraction through $u$
makes the relative profile constant on that interval.

\subsection{Counting last mergers}\label{sec:merge}

Consider $h+1$ consecutive starts on column zero,
$1\le h\le CW_n$, and a finite deterministic ordered
slope sample in a window of width $C/Q_n$. Let $D(w)$
be the longitudinal position of the last merger in
path order on the bottom ray. Charge a profile
change to the lower of the two consecutive sampled
slopes. For $S\ge n$ let $U_S$ count charges with
$S\le D(w)<2S$. Then
\begin{equation}\label{eq:merger}
 \PP(\exists w:\ S\le D(w)<2S)+\EE U_S
 \le C(1+(S/n)^{1/3})(h+S^{1/6})/W_S.
\end{equation}
The count for $D(w)<n$ has bounded moments of every
fixed order.

Cover the window by $C(1+(S/n)^{1/3})$ cells of
width $S^{-1/3}$. In one cell centered at $t$ translate
the segment by all deterministic $(i,j)$ with
$0\le i\le S/16$ and $|j-ti|\le W_S$. Their number
is of order $SW_S$. Apply stationarity after
summing over shifts. The forward and backward
cone tests at cutoff $R=\lceil S^{1/6}\rceil$ for all
the shifted starts bound returns to their start
columns by $R$ steps. The moving-ray estimates at
scale $S$ bound offsets and subcosts in the bands
below by polynomial allowances of a stretched
exponential variable $H$. In obtaining subcost
bounds use a far contact at a fixed multiple of
$S$ beyond $10S/c_*$ so that all relevant visits
occur before it. Discard $H>S^\chi$ for small
fixed $\chi$, excluding reversals of size $S/50$
by the reduced subcost bound. The bad-event
probability is superpolynomial in $S$.

For a single shifted segment let $R_*$ be a
dyadic advance cutoff for its starts and guards.
Its tail is bounded by $C(h+1)e^{-cr^\delta}$.
When $D<2S$ the merger occurs within
$C(S+R_*)$ steps by advance, also for negative $D$.
A first contact at a sufficiently large multiple
of $S+R_*$ is therefore common to all starts and
missed by every guard. It has $O(S+R_*)$ possible
heights. Each such vertex can pay for at most
one charged slope. If two charges shared it, all
intervening directions including the successor
of the first charge would have the same relative
profile. Thus even on a bad sample the count has
polynomial moments, and Cauchy--Schwarz makes its
bad-event contribution negligible.

Use three fractional vertex covers in strips
$[.2,.3]S$, $[.7,.8]S$ and $[3,4]S$, using
last-left to first-right cuts. At a deterministic
integer allowance $l$ cover all paths with
width and cost budgets polynomial in $l$. For
the level $l=\lceil H\rceil$, the product of
masses $M_1M_2M_3$ has bounded fixed moments
by H\"older at each deterministic level and
summation with the tail of $H$. When $S\le D<2S$
the third crossing lies on the common tail by
the reversal bound.

Fix a support vertex $u$ of the third cover and
a starting column $i$. At a shift at most one
charge uses $u$, by the common-vertex property.
For the existence event take one representative
per shift even if it is uncharged. The bottom start
and a last-merging start have different first hits
of $\lfloor S/2\rfloor$ on their canonical paths
to $u$, since a common first hit before the merger
would give an earlier common tail on the way to $u$.
Mark the last contacts with column $i$ before
the first hit of the half column. They are
within $R$ steps of the starts. At each mark
the continuation to $u$ specifies a color, the
first hit of the half column. Distinct colors
give disjoint segments between the columns,
so the colors are in nondecreasing order of mark
height. There are at most $M_1M_2$ distinct
colors for this $i,u$. Indeed place product
weights on ordered pairs of the first two
covers' vertices along one representative path
of each color. Each path receives at least one,
and distinct colors cannot share a pair because
the canonical segment between the two vertices
would determine the same first half-column hit.
This hit lies between those visits by the
reversal bound. This is the fractional
pair-counting argument of \cite[Lemma 20.5]{P}.

A shifted segment supplying two colors has a
change of marked color within its enlargement
by $R$ at both ends. Each change admits at most
$C(h+R)$ vertical shifts. Sum with the third
cover weight at $u$, then sum over $i$, to get
$CS(h+R)M_1M_2M_3$. Divide by the number of
shifts, take expectations and sum the cells.
This proves \eqref{eq:merger}. For $D<n$ use
only the third cover at $S=n$ and the same
exceptional count bound to obtain the moments.

The dyadic sum beyond $Ln$ is at most
\begin{equation}\label{eq:tailmerge}
 C\{(h/W_n)L^{-1/3}+n^{-1/2}L^{-1/6}\}.
\end{equation}
Both terms are retained. At a fixed $L$ counts
through $Ln$ have bounded second moments by
the third-cover argument on finitely many cells.
This and the tail bound give uniform integrability.
Exhaust the dense sample by finite lists. Total
change count and merger existence in a given range
are nondecreasing under insertion of slopes.
The bounds hold before exhaustion and pass to
the countable list. In particular its merger
positions have an almost surely finite supremum.
The finite count and local constancy at sampled
directions give a right step extension $h_w^+$
and its left limit $h_w^-$ on each finite row.
For a finite general set of starts take contacts
on one later column, lying in an almost surely
finite segment uniformly in the chart by advance.
The row bounds then give uniform merger positions
for the original starts. A subsequent guarded
column has finitely many possible common vertices.
This gives finite local changes on any finite set
and a measurable right-continuous field with left
limits in the compact-open topology.

For a compact set of scaled starts first put all
contacts on a later column into a deterministically
enlarged interval with probability near one by the
moving-ray bound. Apply \eqref{eq:tailmerge} on
that interval. Advance bounds the steps of the
merger even if its position is behind the contact
column. Thus there are tight scaled times by
which all these starts merge for each sampled
direction, simultaneously over the sample.

\subsection{Alignment and the invisible contact}

Define the rescaled reward profiles by
\[
 Z_n^\xi(X_n z)=
 \frac{\ell_v(-z)-h_{v+a(v)\xi/Q_n}^+(z)}{b(v)Q_n}
\]
and interpolate at fixed scaled height on consecutive
columns as in L. The assertions below allow deterministic
moving $v$ in compact subcharts and deterministic rounded
row endpoints tending to their scaled values.

\begin{theorem}\label{thm:row}
Assume P, including Corollary 20.4 as above, and L.
Jointly with the finite field, $Z_n^\bullet$ converges
on compact intervals of local slopes in $J_1$ with
state space $C_{\rm loc}(\R^2)$ to the right directional
Busemann field of the directed landscape, with one
angular time change for the whole field.
On a deterministic transverse interval of scaled
length $r>0$ at time zero, the exact relative-profile
changes and the changes between its two ends converge
as lists, including their locations and both one-sided
profiles. The probability that the two lattice change
sets differ tends to zero. Their expected count on a
local slope interval $I$ tends to
$2\sqrt{2r/\pi}\,|I|$.

In original units, for a deterministic transverse
segment of $h$ lattice spacings and a physical slope
interval $[c,e]\Subset(-1,1)$, either count $N_h$
satisfies
\[
 \frac{N_h}{\sqrt h}\longrightarrow
 2\sqrt{2/\pi}\int_c^e a(v)^{-3/2}\,dv
 \qquad\text{in }L^1 .
\]
\end{theorem}

\begin{proof}
Use the moving-ray representation together with the
tight merger bounds. Given any sequence of sampled
local slopes $\xi_n\to\xi$, take diagonal path limits
from a countable dense set of starts including the origin.
In each compact the limiting rays merge by a finite
time, since the lattice paths had a common tail by
that time. Thus they belong to one class across all
starts, also for moving starts by the same bounds.
The continuum classification
\cite[Theorems 1.5, 1.7 and 1.8(iv)]{Busani} and
\cite[Theorems 5.9, 7.1 and 7.3]{BSS} gives one class
at an ordinary direction and two at a discontinuity.
A ray in a class calibrates its field by cutting at a
late common point and using domination on each piece.
At a common lattice contact $u$ after the mergers,
\[
 Z_n^{\xi_n}(X_n z)=K_n(X_n z,X_n u)-K_n(0,X_n u).
\]
The contact is common on the whole compact and is
precompact after rescaling. L and calibration show
that all global cluster values are among the two
continuum side values, with one sign for the whole
plane. At each deterministic local slope the limit
is unique almost surely.

For separated rational heights $x<y$ the last contacts
of the corresponding lattice rays with their initial
column are ordered by the $n^{1/6}$ cutoff. The ray
from $y$ with lower slope $w$ meets the ray from
$x$ with higher slope $w'$ because their order
reverses far out. Their meeting $m$ gives
\[
 B_w(y,x)\ge T(y,m)-T(x,m)\ge B_{w'}(y,x),
 \qquad B_w(y,x)=h_w(y)-h_w(x).
\]
Thus the upper-minus-lower increments of $Z_n$ are
nondecreasing for these separated pairs. By
\cite[Theorem 5.1(v) and Theorem 5.5(ii)--(iii)]{BSS}
there are finitely many visible cuts on each compact
test window and every global jump is detected on the
time-zero line by a separated rational pair. Choose
a detecting pair and a midpoint threshold at each
visible cut. In a small interval about the cut the
threshold is crossed once, by monotonicity and
convergence at ordinary slopes on both sides.
The crossing locations tend to the cuts. Right and
left limits are represented on each finite lattice
window by sampled directions arbitrarily close on
the required side. The cluster property forces the
correct side even for sequences tending to the cuts.
Map the limiting cuts to these crossing locations
by linear interpolation with the endpoints fixed.
The same cluster property gives uniform convergence
on the tested compact after this time change.
Increase the compact windows slowly with $n$ in the
summably weighted compact-open metric. This gives
one angular time change for the field. Deterministic
angular endpoints are ordinary almost surely.

For exact counts, consider two sampled slope
sequences tending to one local slope. If the limiting
families have one class, their anchor rays share a
band beyond both merger bounds. All starts of both
lattice families have a common vertex there, by
the exact test on two separated subbands and
canonical agreement between contacts. This gives
equality of their whole relative rows.

Suppose the limits have distinct signs but equal
endpoint increments on $[A,B]$. Their continuum
difference is nondecreasing on the row by BSS
Theorem 5.1(iii). It is constant on a strictly larger
interval $[x,y]$ containing $[A,B]$ in its interior.
Indeed the support of variation is contained in the
corresponding splitting set by
\cite[Theorem 8.2 and (8.3)--(8.4)]{BSS}, and
Theorem~2.10(ii) there excludes each deterministic
endpoint from the union of these sets across all
directions. This is where deterministic endpoints
are used, although the tested slope can be random.

Take the rightmost plus ray from $x$ and the
leftmost minus ray from $y$. They are eventually
strictly reversed by BSS Theorem~7.1 and Remark~7.4.
At their first contact $t_*>0$, the endpoint increments
at $(x,y)$ are equal for the two signs, and the ordered
path positions in BSS Lemma~7.5 are equal. The lemma
allows the same slope with signs $-,+$. It identifies
the two rightmost rays from $x$ up through $t_*$, and
the two leftmost rays from $y$ up through $t_*$. Hence
for each sign its two extrema, the rightmost from $x$
and the leftmost from $y$, meet at $t_*$. They have
distinct starts at the same time, so BSS Theorem~6.3(iv)
makes them coincide thereafter. Its spatial ordering
squeezes every ray of that sign from an inner start
between these two extrema.

It remains to compare the two signs beyond their contact.
Restrict the original plus ray from $x$ and minus ray
from $y$ to a common finite time interval containing
$t_*$ in its interior. Their overlap is an interval
by \cite[Lemma 3.3(2)]{Networks} and is more than one
point by \cite[Lemma 5.1]{Networks}. There is no overlap
before $t_*$ by definition of first contact. There is
therefore an open band \emph{after} $t_*$ on which both
signs and every inner start share one graph.

On two smaller separated rational subbands the
joint lattice visit diameter must vanish in scaled
units. Otherwise extract offending moving starts and
paths. Since the tested endpoints converge strictly
inside $[x,y]$, their subsequential starts lie there.
The uniform merger bound with the anchor ray identifies
each limiting sign even for these starts, so the
common band contradicts the nonvanishing diameter.
The exact test forces every path to meet a fixed
reference on both bands. The meetings occur in
order. Between them canonical subpaths coincide,
so a reference vertex in the intervening gap is
common to every lattice path of the two families.
Subtract through that vertex to obtain exact equality
of the relative rows. This finite contact suffices
even when two lattice families have different tails.

Each visible limiting row cut has a strict endpoint
jump, so uniform convergence including left limits
forces a lattice change at its aligned cut.
If an extra lattice change remained, choose sampled
slopes on its two sides arbitrarily close together
and on the same side of every aligned visible cut.
Pass to a common limiting slope. The cluster and
alignment assertions imply equal limiting endpoint
increments, so the common contact just proved
contradicts an extra change. The scalar and row
lists agree eventually in the representation and
both converge. This works jointly for finitely
many deterministic intervals. By
\eqref{eq:tailmerge} and the second moment bound
through $Ln$, expectations converge too.
BSS Theorem D.5(v) gives the mean
$2\sqrt{2r/\pi}|I|$ for the stationary horizon.
Its row law has variance rate two and drift
$2\xi$ by BSS Theorem~5.3(iii), consistent with
$g''(v)a(v)^2/b(v)=2$.

For the physical interval use slope cells of
width $h^{-1/2}$ and $n=\lfloor h^{3/2}\rfloor$.
At left endpoint $v$ the scaled row length and the
local slope length both tend to $1/a(v)$. The
mean per cell tends uniformly to
$2\sqrt{2/\pi}a(v)^{-3/2}$ by deterministic moving
cell convergence and compactness. A partial cell
has bounded mean and deterministic endpoints
contribute no cuts. Summing gives the stated
integral for the normalized mean.

For the $L^1$ claim, two arrays of full cells whose
centers have distinct limits converge jointly to
independent limiting counts. For finitely many
landscape evaluations at strictly positive times
use deterministic tubes of sufficiently small
macroscopic radius about the two central lines
over the evaluation range, with a fixed positive
longitudinal margin still bounded away from
time zero. The tubes are disjoint eventually.
Finite-path localization makes the free evaluations
equal the tube-restricted ones with probability
tending to one, and the latter are independent.
Countable dense evaluations and continuity give
independent limiting future landscapes, including
time-zero starts by continuity. The limiting row
is measurable from its future by
BSS Theorem~5.1(vi) and right extension. The
exact-count convergence is joint with these fields.
Truncate cell counts at $M$. For centers
separated by $\delta>0$, the truncated covariances
tend uniformly to zero by the subsequence argument.
The fraction of pairs of centers within $\delta$
is $O(\delta)$. Fixing $M$ and then sending
$\delta$ to zero gives vanishing variance of the
truncated normalized sum. Uniform integrability
makes the mean normalized truncation error tend
to zero with $M$. This proves $L^1$ convergence.
\end{proof}

The jump marks under expected counting measure also
transfer. For a bounded continuous test of the
location and the one-sided profiles, take the
expected sum of the tests and divide by the expected
count. List convergence and uniform integrability
give the analogous stationary-horizon ratio.
For length $r$, BSS Lemma~8.6 and Theorem~8.8 give
the first-separation density $1/(2\sqrt{rz})$ on
$(0,r)$. Given $z$, the end jump has law
$2\sqrt{r-z}|G|$ for a standard normal $G$, by
reflection for the restarted running maximum.

The proposed lattice convergence in
\cite[Theorem 28.1]{KPZ}, under \S1, (1.3) and
\S27, (27.1) there, concerns countable lists of
deterministic converging local slopes and local
$L^p$ convergence in the slope parameter, for finite
$p$. Its hypotheses include a density and the planar tail condition
$\PP(\omega>u)=o(u^{-5/4})$, with stronger tails for
its constrained versions. For moving frames its separation
condition is $N^{1/3}|\det(e_i,e_j)|\to\infty$. Its
time and space are reversed relative to the convention above. The exact-list
assertion uses the lattice common contact in
addition to the limiting directional field.

\section{Limits along actual vertices}\label{sec:vertex}

Write $S_\nu=\operatorname{supp}\nu$ and define the
closed additive group
\[
 \Gamma=\overline{\langle 2a_0,\ s-a_0\ (s\in S_\nu)\rangle}.
\]
For a direction $w$ let $\mathcal H_w$ be the set of
limits along escaping lattice vertices in that direction.

\begin{theorem}\label{thm:vertex}
Assume P and L as in Sections~\ref{sec:three}
and~\ref{sec:row}. Simultaneously for every direction $w$,
all ray fields are the side fields $h_w^-,h_w^+$ and
both sides are realized by rays. Moreover
\[
 \mathcal H_w=\{h_w^-,h_w^+\}\cup
 \{\min(h_w^-,h_w^++c)-\min(0,c):c\in\Gamma\}.
\]
For $\Gamma=\R$ the entire vertex boundary is a circle.
For $\Gamma=g\Z$, $g>0$, its pure fields form a Cantor
set and every genuine mixture is isolated.
\end{theorem}

\subsection{Classification and the obstruction from parity}

At a fixed root the rays of the sample through any
fixed prefix occupy a cyclic interval. At each depth
there are finitely many words, so every one-sided
prefix limit exists and points in the indicated
direction by Lemma~\ref{lem:steps}. On every finite
start set the bounded merger positions in
Section~\ref{sec:merge}, at fixed scale and finitely
many windows covering a chart, give a later common
column reached through bounded prefixes. After the
merger, canonical tails coincide. Hence each side
family coalesces across all starts and its relative
field is exactly the side limit. Deterministic
direction stabilization handles chart seams.

If the two sides form the same canonical tail class,
they agree from a common root by consistency.
Any other canonical ray can be inserted into the
same tree. For a vertex far out on that common
ray, the two bracketing directions use it and the
backward guard misses it. The inserted ray must use
it too by the interval property. Send the vertex to
infinity. If the side classes differ, a canonical
ray in neither class would have only finitely many
common vertices with each of the two sides and
hence violate Theorem~\ref{thm:three} after
truncating tails. Thus every canonical ray belongs
to one of the two classes.

If $H\in\mathcal H_w$, diagonal prefix limits of
canonical paths to its defining targets calibrate
$H$ from every site, so $H(x)=T(x,u)+H(u)$ on
the limiting path from $x$. Those paths point in direction
$w$ by Lemma~\ref{lem:steps}. If the path from $x$
belongs to side $i$, domination of $H$ gives
\[
 H(y)-H(x)\le T(y,u)-T(x,u)
       \longrightarrow h_w^i(y)-h_w^i(x).
\]
For a used side, $d_i=\sup_y(H(y)-h_w^i(y))$
is therefore finite, attained at each start using
it. Give unused sides coefficient $+\infty$.
It follows that $H=\min_i(h_w^i+d_i)$ with
$\min_i d_i=0$. Now let $H$ be the limit along
any ray with arbitrary tied choices. At infinitely
many vertices $u$ of that ray the same term of the
minimum is active. For each fixed $y$,
\[
 H(y)\le h_w^i(y)+d_i
 \le T(y,u)+h_w^i(u)+d_i=T(y,u)+H(u)\longrightarrow H(y)
\]
by the defining ray limit and calibration along
it. Hence $H$ equals that term and normalization
gives $d_i=0$. This proves the pure-ray assertion.

The directional projection on the vertex boundary
is well defined and continuous. To see this, for
$|y|\le r$ stop the calibrating rays from $0,y$
when they first reach distance $Mr$ from their
own starts. The contacts $u_0,u_y$ satisfy
\[
 T(y,u_y)-T(0,u_y)\le H(y)\le T(y,u_0)-T(0,u_0).
\]
By P(i) and polynomial unions the uniform shape
error on boxes of radius $(M+2)r$ is $o_M(r)$
almost surely. Lemma~\ref{lem:steps}, uniformly
over those starts for steps at least $r$, puts
their contact directions at $w+o(1)$. Taylor
expansion gives
$H(y)=-D\mu(w)y+O(r/M)+o_M(r)$. Send $M$ to
infinity after $r$. Thus the direction is unique
by strict convexity and differentiability.
The joint set of directional limits and fields
is compact, as the intersection of closed tails
of the site data in the product of the circle
and the compact coordinate bounds. Uniqueness
therefore gives continuity of projection.

Let $\pi(x)=(x_1+x_2)\bmod 2$ with representatives
zero and one. All path costs to a common terminal
give differences in
$a_0(\pi(x)-\pi(y))+\Gamma$, since each edge
has cost in $a_0+\Gamma$ and path length parity
is fixed. The cosets are closed and survive passage
to limits. Put $D=h_w^--h_w^+$. For a genuine
mixture choose $D(x)<c<D(y)$. Its increment at
$(x,y)$ is $h_w^-(x)-h_w^+(y)-c$, so the coset
condition forces $c\in\Gamma$. The same formula
shows that this strict intermediate increment
identifies a unique normalized mixture at $w$.
As a function of the shift it varies with slope
$-1$ between $D(x)$ and $D(y)$ and is constant
outside.

\subsection{A two-source attainment lemma}\label{sec:attain}

\begin{lemma}\label{lem:attain}
Fix two sites $x,y$ and an offset
$t\in a_0(\pi(x)-\pi(y))+\Gamma$. Fix two
prescribed regular directions in a forward chart.
On strict straddling of $t$ by their directional
increments at $(x,y)$, there are arbitrarily distant
vertices $z$ in any slightly enlarged wedge with
$|T(x,z)-T(y,z)-t|<\varepsilon$ for each
$\varepsilon>0$. In a discrete coset the error can
be taken smaller than half the spacing, giving equality.
The assertion holds on a common event for countable
choices of sites, thresholds, wedges and tolerances.
\end{lemma}

\begin{proof}
Use launch times $0,t$ and write
$F=\min(T(x,\cdot),t+T(y,\cdot))$. Red is the
first source, with ties assigned to red. At column
$i$ use the winning times and colors in the
half-plane $z_1\le i$, denoting its minimum by
$F_i$. All columns in a sufficiently distant wedge
slab have both sources strictly to their left.
This leaves the open half-plane to the
right of each column available for changing costs.

The constrained colors are eventually strict and
opposite on the two staircase boundaries of the
wedge. Indeed the constrained distances are
between the free and strip distances, and by P(ii)
their excess is almost surely at most a power of
$\log i$ there, by summable tails. Prefixes of
constrained minimizers through step $\lfloor\beta i\rfloor$
are free optimizers for small fixed $\beta>0$,
by the linear cost exclusion for an excursion to
the forbidden column and the coordinate upper bound
to all sites of distance at most $\beta i$.
At that step the displacement has length of order
$i$. The triangle deficit for that displacement
and the remaining displacement is $o(i)$ by the
uniform shape bound, since the full path has
sublinear excess. Curvature implies the direction
of the prefix tends to the wedge-side direction.
Lemma~\ref{lem:steps} then gives that all prefix
limits follow rays of that prescribed direction.
A fixed common vertex of all their rays occurs in
all sufficiently late constrained prefixes by
compactness, and the initial distance to it is
free. Their remaining constrained cost to the
target is the same for both sources. This proves
the color assertion by exact fixed-direction
stabilization. Between columns $n$ and $2n$
use the dual bonds crossing unlike colors.
Each interior dual vertex has even degree, the
two boundary staircases have no crossings, and
the transverse ends each have odd parity. A
simple dual path connects the ends and has at
least $n-O(1)$ edges. This uses only the coloring
of the vertices and allows the constraint to
vary by column.

We detail the locality estimates used to find
candidate pairs on this path. At dyadic $R$ about
a site require uniform shape error $CR^{3/4}$ in
a fixed multiple of its radius-$R$ box, coordinate
upper costs $CR$ and $C\delta R$ at distances at
most $\delta R$, and a linear cost exclusion for
simple long paths stopped at first exit. The
tests can be made inside a larger fixed multiple
of the box. Indeed the long-path exclusion
prevents an exit from helping an inner minimizing
path by comparison to the coordinate bound.
P(i) and polynomial unions give failure
$Ce^{-cR^\omega}$. Call a site good from cutoff
$L$ when these tests hold at all dyadic scales
from $L$ on. From a good site, on any simple path
of additive excess at most $D_0$ over the free
distance, the displacement at step $m$ has
length at least $cm$ for $m\ge C(L+D_0+1)$.
This follows as in Lemma~\ref{lem:steps}, since
the prefix has excess at most $D_0$ by replacement
and loop removal. The triangle deficit on
$[m,2m]$ is at most $Cm^{3/4}+D_0$. Subtract
the supporting plane and sum angles to the
actual endpoint as in that lemma. The angle
error is $C(m^{-1/8}+\sqrt{D_0/m})$.
For paths to either source from a far wedge site,
the reversed secants have a fixed negative
longitudinal margin. Increasing the cutoff
constant gives advance to the left at least
$cm$ for $m\ge C(L+D_0+1)$.

We need this goodness on most of a potentially
winding interface. Here is the packing estimate.
For a connected set of $k\ge c n^\alpha$ dual
edges in a box of diameter $Cn$, at scale
$R_j=2^jL$ allow a bad fraction
$\delta_j=c_0\delta/(j+1)^2$. A bad incidence
may be failure at any site within a fixed
power $L^A$ of an endpoint. It has probability
at most $C(1+L^A)^2e^{-cR_j^\omega}$ and
determining-box radius $d_j=C(R_j+L^A+1)$.
Above a large power of $\log n$ sum failures
directly over the box and scales. Below it,
$\delta_j k$ bad incidences yield
$p=\lfloor c_1\delta_j k/d_j^2\rfloor$ bad
centers with disjoint boxes, by greedy packing.
Visit them in order in a doubled spanning tour
of length $O(k)$. The number of lists is at
most $Cn^2[C(1+k/p)^2]^p$ by distributing the
absolute coordinate increments among $2p$ slots,
with signs and bounded incidence types.
For disjoint boxes the failure probabilities
multiply. Since $k/p\le C d_j^2/\delta_j$ for
large $n$, taking $L$ large makes the stretched
exponential dominate the counting factor and
the neighborhood factors. The residual error
$Cn^2 e^{-c'pR_j^\omega}$ sums over scales and
sizes faster than any inverse polynomial in
$n$, since $p$ is at least a positive power of
$n$ divided by a polylogarithm. This proves the
claim with total bad fraction $\delta$. For an
additional maximum-weight test in a fixed
arbitrarily large box, use the same one-scale
argument, choosing the threshold large only
after fixing its radius.

At a good site $(i,j)$ the separate constrained
distance from each source is at most its free
distance plus $CL$. In reverse path order all
visits to column $i$ of a free minimizer lie
within $CL$ steps of the site by the preceding
advance bound. Truncate at the first arrival
in forward order and complete vertically at
cost $O(L)$ by the local coordinate bound.
In particular $F\le F_i\le F+CL$ on good
sites. A vertical color transition already
provides two ports in one column. For a
horizontal color transition $(i,j),(i+1,j)$
follow the winning half-plane path to the
second site. Its first entry to column $i+1$
comes from $(i,j')$ with $|j'-j|\le C'L$,
by backward advance for additive excess $CL$.
Its prefix to that point is in the smaller
half-plane. A better rival prefix there
would contradict optimality at the second
site, and a red tie would also contradict
a strict blue win. Thus $(i,j')$ has the
color of the second site in the smaller
problem, giving a vertical transition on
column $i$ within $C'L$. Impose goodness
throughout this neighborhood of the
original chain edges. Each pair can be
charged by at most $C(L+1)^2$ chain edges.
Using also a fixed maximum-weight test
there gives at least $c_L n$ pairs with
opposite colors and connecting weight
at most $M_0$. For bounded support take
$M_0=\sup S_\nu$. All further local
tests below are imposed on neighborhoods
of the original chain edges, with bad
fractions of total sum less than one,
before dividing by this multiplicity.

We construct a finite pair of routes at
such a pair. Translate and reflect so the
red port is $u=(0,0)$ and blue port is
$v=(0,1)$. Write their launched arrivals
as $\alpha,\beta$, and $d=\beta-\alpha$.
The vertical edge bounds $|d|\le M_0$,
since $F_i$ is dominated by the constrained metric.
Modulo $\Gamma$, the red arrival is
$a_0(\pi(u)-\pi(x))$, and the blue arrival is
$t+a_0(\pi(v)-\pi(y))$. Inserting the coset of $t$
and using $2a_0\in\Gamma$ gives $d+a_0\in\Gamma$.
For an error $e>0$, choose $3e<\varepsilon$ and, in
the bounded case, $e<(\max S_\nu-a_0)/4$. Approximate
$-(d+a_0)$ by $2a_0 l+U_2-U_1$ within
$e$, with integer $l$ and $U_i$ sums
of finite lists of excesses $s-a_0$
with $s\in S_\nu$. This is precisely
membership in the closed generated
group. Compactness of the set of
admissible $d$ in $[-M_0,M_0]$ gives
a finite menu for this tolerance.
Take $b_*\in S_\nu$ at least as large
as the menu entries and $M_0$ and
strictly above $a_0+e$, using the upper support
endpoint for bounded support. For unbounded support
this choice is made after the finite menu.

Run both routes east at cost $a_0$ for
$P_0$ steps. The lower then goes down
$r_1$ steps, the upper up $r_2$ steps,
where $r_2-r_1=l$. Run both east a further
$L_1$ steps on the separated rows,
placing the prescribed excess lists there.
At $X=P_0+L_1$ return vertically to
$z_*=(X,0)$. All other road prices are
$a_0$. The two tip prices are
\[
 p_1=\alpha+a_0(X+2r_1)+U_1,qquad
 p_2=\beta+a_0(X+2r_2+1)+U_2
\]
and differ by less than $e$. Mark each
road vertex by its cumulative launched
cost, giving the common tip the lower
price $p_*=\min(p_1,p_2)$. Write
$U=U_1+U_2$, $R=r_1+r_2+2$ and
$D_*=2a_0R+U$. Choose $r_1,r_2$, then $L_1$,
large enough also to hold the lists, and then $P_0$
so that
\begin{align*}
 (b_*-a_0)\min(r_1,r_2)&>2M_0+2U+2a_0+2e,\\
 (b_*-a_0)L_1&> D_*+2M_0+2a_0+2e,\\
 (b_*-a_0)P_0&>D_*+b_*R+2e.
\end{align*}

We verify the price protection. On one
road a subpath without opposing vertical
steps is a shortest lattice walk in step
count. If it sees both opposing legs it
has horizontal separation at least $L_1$,
and its excess over $a_0$ times direct
distance is at most $D_*$. For different
roads on stems or first legs, the initial
difference is at most $b_*$ and is
paid by the one row of initial separation.
Further vertical displacement has
opposite geometric signs for the roads
and its price difference is bounded by
$a_0$ times the remaining separation.
On opposite final legs compare backwards
from their tip prices. The difference is at most
$e+a_0|p-q|_1\le b_*|p-q|_1$ for distinct vertices.
For a separated horizontal portion versus
the other road's stem, first leg or
separated portion, comparison from the
ports gives $M_0+a_0|p-q|_1+U$.
For a separated portion versus the
opposite final leg, compare backwards to
the tip, which gives $e+a_0|p-q|_1+U$.
The vertical distance in both cases is
at least $\min(r_1,r_2)$. For the
remaining pair, a stem or first leg
versus the opposite final leg, the
horizontal distance is at least $L_1$
and the bound is $M_0+a_0|\Delta x|+D_*$.
All inequalities are thus Lipschitz with
constant $b_*$. Into the tip only the
oriented increase is needed, and it is
bounded by using the given road's own
terminal price instead of $p_*$. In
particular the tolerance is never
charged at intermediate transitions.

Extend the marks on the face by $F_i$.
If all vertical face bonds in the
controlled interval have cost at most
$B\ge b_*$, the marks there and on the
roads satisfy the required Lipschitz
inequality with constant $B$. From a
face site $(0,j)$ to a stem site
$(x',j_0)$ the difference is bounded by
$B|j-j_0|+a_0x'$. For a later road site
$(x',k)$ it is bounded via the port by
$B|j-k|+BR+a_0x'+D_*$. This is at most
$B(|j-k|+x')$ since $x'\ge P_0$ and
the last displayed choice remains valid
with $B$ in place of $b_*$ (it implies
$P_0>R$). Between face sites the
half-plane triangle inequality also
bounds the difference by the cost of
any half-plane path.

A finite shield suffices even for
unbounded support. After fixing the
geometry, bound the original road prices
and short coordinate connections to the
red port by $M_1$, using a geometry-sized
box and the packing estimate. Let $C_1$
bound the ideal marks relative to $F(u)$
using the defect $CL$ and the finite
menu, let $N_0$ bound the number of road
edges and $K_1$ the original cost of a
connection from the tip to the red port.
A simple path winning in the ideal
modified field reaches the tip by
$F(u)+C_1$. On restoring it to the
original costs it has excess at most
\[
 D_0=C_1+2+M_1N_0+K_1
\]
over its own free minimum, provided
the changed off-road costs only increase.
Indeed all restored road costs add at
most $M_1N_0$, and the original launched
minimum at the tip is at least $F(u)-K_1$.
Impose the good-center tests at every
possible tip from a new fixed large cutoff
$L'$, using the packing estimate after
the geometry has been fixed. The
backward advance test with this $D_0$
bounds the backward step index of every
visit on or to the right of the face by
$C(L'+D_0+X+1)$. Indeed the tip lies $X$
columns to the right, and farther steps advance
to the left by at least a fixed multiple of their
step index. This implication is in the original
medium for the restored path. Fix a radius $R_0$
covering these sites and the geometry,
with a margin. Only then impose a
maximum $M_2\ge M_1$ on original bonds
in this square, by the one-scale
packing estimate. In bounded support
take $B=\sup S_\nu$. For unbounded support choose
$B\in S_\nu$ at least $M_2,b_*$. Put
price $B$ on all off-road edges in the
right half-square, including edges from
the face to its right, leaving the face
edges untouched. Restoring off-road
prices can only decrease costs.
The radius was chosen before $B$,
so this argument prices excursions
without a circular choice of radius.

Take a simple winner to the tip. All
its right excursions are within the
shield by the restoration estimate just
proved. The price up to its first face
contact is at least that face mark.
Between consecutive marks a left-side
piece pays the oriented difference
by the half-plane triangle inequality.
Road edges pay their oriented increase.
Other right excursions consist of
$B$-edges until they reach a mark, and
pay their oriented difference by the
verified direct-distance inequalities.
Telescoping gives the lower bound $p_*$.
Both source paths through their own
ports supply the upper bounds $p_i$.
Thus each launched time at the tip lies
between $p_*$ and its own $p_i$.

For each deterministic label given by
a port position and vertical ordering,
redraw the entire same half-square mask
from the original product law, using
the largest size over the menu. Fix the first
compatible template for each candidate in the
input. Every template has probability at least
$p_\varepsilon>0$ of being approximated
within total absolute price error $e$.
This follows from the definition of
closed support and finiteness of the
menu, even if its extrema are not atoms.
Free distances change by at most this
total error, since paths are simple.
Hence the successful tip is passing,
meaning $|T'(x,z_*)-T'(y,z_*)-t|<3e<
\varepsilon$, with $F'(z_*)\le F(u)+C_1+2$.

It remains to find passing sites in
the original medium. Use a deterministic
enlarged wedge slab $G_n$ containing all
candidate ports and tips. Suppose the
input has fewer than $m$ passing sites
in $G_n$. Order output passing sites by
arrival $F'$ with a fixed tie-break.
If the successful tip is not among the
first $m$, some one of those $m$ is
newly passing, with arrival at most
$F(u)+C_1+2$. At that site at least one
source arrival changed. In the medium
with the earlier value, its optimizing
path uses a modified edge. Its launched
price is at most $F(u)+C_1+2+\varepsilon$.
The prefix to its first changed edge
uses unchanged prices and arrives by
no less than $F(u)-C'$ by an original
connection back to the port using
$M_2$. The suffix then has bounded cost
in the earlier medium, and in the original
medium after adding at most $M_2$ times
the finite mask size. By (2.1) applied
in the input at every possible first
changed-edge endpoint in a deterministic
enlargement, with error $O(n^{-5})$ every
such simple path has length $O(\log n)$.
The same output proximity holds if the
tip itself is among the first $m$.
This step works also with zero prices.

On the good input event $A$ of opposite
side colors and fewer than $m$ passing
sites there are at least $c n$ candidate
labels, each with success probability
at least $p_\varepsilon$. Every success
from $A$ has its label within
$O(\log n)$ of one of the first $m$
passing sites in the output. For each
fixed label its unconditional output
has the input product law. Summing its
output-only proximity test therefore gives
\[
\begin{aligned}
 p_\varepsilon c n\PP(A)
 &\le \sum_j\PP(A,\ j\text{ is a candidate and succeeds})\\
 &\le \sum_j \PP(O_j(\omega^{(j)}))
 = \EE\sum_j\mathbf 1_{O_j(\omega)}
 \le C m(\log n)^2.
\end{aligned}
\]
Here $\omega^{(j)}$ is the result of the fixed-mask redraw
at label $j$ and $O_j$ uses only its argument to check proximity
to the first $m$ passing sites. The last bound counts lattice
labels in $m$ balls of radius $C\log n$, each with the two
possible vertical orientations.
Use $m=\lfloor n^{1-\zeta}\rfloor$ with
$0<\zeta<1$ and sum the bounds and
the discarded probabilities on dyadic
$n$. On eventual straddling there are
passing sites arbitrarily far out.
Take a countable intersection for the
stated tests. This completes the
proof of Lemma~\ref{lem:attain}.
\end{proof}

To finish Theorem~\ref{thm:vertex}, choose
a countable dense set of thresholds in
each admissible coset, all of them if
discrete. A genuine mixture has a strict
witness pair. Its increment is admissible
when $c\in\Gamma$. Bracket the direction
by sampled directions tending to it from
both sides. Their increments eventually
strictly straddle the witness value and
its sufficiently close admissible
approximants. Use Lemma~\ref{lem:attain}
in shrinking wedges with increasing
radii and vanishing tolerances. Every
subsequential limit on these vertices has
the indicated direction and witness
increment. Necessity and uniqueness
from the witness pair identify the
mixture. The two extremes are already
attained by rays.

The two possible groups are the line
and a nonzero discrete cyclic group.
For the line, cut the angular circle
at an ordinary direction and insert
intervals of positive summable lengths
at its countably many field jumps.
Use angular length plus cumulative
inserted length as coordinate. Within
a jump traverse the mixtures by decreasing
$c$ from $\sup D$ to $\inf D$,
compactifying infinite endpoints.
The strict witness argument gives
injectivity, and the directional
projection separates distinct directions.
Continuity across directions follows
on every finite test set by exact
one-sided local step constancy of
both side profiles, hence of their
normalized minima. This yields a
continuous bijection from the compact
circle. With discrete group a strict
witness pair isolates any genuine
mixture in its own fiber, and the
one-sided constancy excludes near
directions with that increment.
The pure set is closed by the same
constancy and perfect by approximation
of either side from distinct directions.
The discrete coordinate cosets make
it zero-dimensional. The
characterization of the Cantor space
then applies to this nonempty
compact metrizable set.

The minimum representation has a
continuum counterpart in the
reward convention of
\cite[Theorems 2.2 and 2.3]{RAS}.
In the lattice proof the attainable
offsets are a separate assertion.
The arithmetic of two competing paths
with suitable local modifications
also occurs in
\cite[Theorem 5.1, pp. 19--21]{GM}.
Here the finite modification is paid
for with bounded contrast even at
disconnected supports, and an
output count returns the comparison
to one unrestricted original metric.

\section{A direction chosen after the prediction}\label{sec:choose}

Take $q=(0,d)$ and set $U(h)=h(0)-h(q)$.
Let $\mathcal R_d$ and $\mathcal S_d$ denote the
sets of its ray and vertex-limit values,
respectively, over a specified angle interval.
A star denotes the full circle. Recall
that $U$ is a time difference in cost units.

\begin{theorem}\label{thm:choose}
Assume P and L as in Theorems~\ref{thm:row}
and~\ref{thm:vertex}. Put $n=\lfloor d^{3/2}\rfloor$.
In a compact forward chart centered at $v$,
use slopes $w=v+a(v)\xi/Q_n$ for
$\xi\in I=[c,e]$, $c<e$ fixed. Hide the tube
\eqref{eq:tube} with $F=n$ and dyadic
$S\asymp n/(\log n)^{B_0}$, where $B_0$ is
sufficiently large. An observer can read its
exterior weights, an independent seed, and the relative
directional profiles between sites $(0,j)$
with $|j|\ge d$, using the same slope and
side in each subtraction. If the observer
announces any interval $J$ of deterministic
width $w_0\ge1$, then
\[
 \PP(\mathcal R_d\cap J\ne\varnothing)
    \le C_\eta d^\eta\min(1,w_0/\sqrt d).
\]
For a fixed $t\in\R$, put
$u_d=g'(v)d+b(v)Q_n t$ and let $u'_d$ be
its nearest point in $a_0(d\bmod 2)+\Gamma$.
Choose the smaller point in a tie and take $u'_d=u_d$
when $\Gamma=\R$. Then
\[
 \lim_{d\to\infty}\PP(u'_d\in\mathcal S_d)
 =\Phi_{\rm G}\left(\frac{t-2cr}{\sqrt{2r}}\right)
  -\Phi_{\rm G}\left(\frac{t-2er}{\sqrt{2r}}\right)>0,
 \qquad r=1/a(v),
\]
where $\Phi_{\rm G}$ is the standard normal distribution
function. The ray bound has exponent $-1/2$ for the
supremum over deterministic unit windows in this local
experiment.
\end{theorem}

\begin{proof}
Fix the confinement power $C_*$ large enough also for the
shorter-horizon test in Proposition~\ref{prop:resolution},
then choose $B_0$ so that both the tube width and the
displacement allowance $W_S\log(2+S)+S/Q_n$ are $o(d)$.
Use a countable dense sample of deterministic slopes
including endpoints, and a common deterministic target
sequence at each sample. All the following equalities
hold on a common event with failure $O_M(d^{-M})$.
For the distant row starts use
Lemma~\ref{lem:steps} from steps of order $\epsilon|j|$,
with error summed over all $|j|\ge d$. Earlier
steps cannot enter the private tube by distance.
At later steps a visit to the tube has step at most
$CS$, by forward advance, and its change in offset
from the central line is at most
$C_M W_S\log(2+S)+CS/Q_n=o(d)$. This
applies to both the sampled rays and all
sufficiently late finite paths to the deterministic
targets, whose secants tend to the prescribed slope.
No uniform stabilization index over the sample
is needed. All rays from $0,q$ cross column $n$
inside a fixed interval $K_n^*$ of half-width
$W_n(\log n)^{C_0}$ about $vn$, by the same
all-step estimate. Starts on $K_n^*$ cannot
return to the tube, since such a return requires
at least $n-S$ steps with nonpositive advance.
The same holds for their late deterministic-target
paths. The polynomial number of lattice starts
on $K_n^*$ is harmless in these error estimates.

Thus the permitted relative observations and the
sampled profiles $f_w(z)=h_w(z)-h_w(z_0)$ on
$K_n^*$, with fixed $z_0\in K_n^*$, have exact exterior
copies. Compute each by subtracting finite distances
to the same targets in the deletion graph and taking
the eventual limit. Countable samples determine the
right steps and their left limits on every finite set.
The reconstruction is measurable, for instance by
successive cuts of the finite step functions, with
fixed defaults on failed tests. It supplies an
exterior copy of any allowed interval rule.
Absolute profiles pinned to the hidden start and
unrestricted distances between exterior vertices
would be different information. In particular a
distance comparison from a neighbor of the hidden
start to a common remote terminal approximates the
hidden comparison within that extra bond's price.
This already defeats a unit-resolution uncertainty
claim for sufficiently small bounded prices.

There are at most one plus the number of changes
distinct sampled profiles on $K_n^*$. Divide it into
$O((\log n)^{C_0})$ segments of length at most $W_n$
with consecutive segments sharing one endpoint.
A change must change a relative segment, since
their overlap fixes the relative constants.
The bounded first moment of
Section~\ref{sec:merge} gives
$\EE N_{\rm true}\le C(\log n)^{C_0}$ for the
number of distinct sampled vectors. This first
moment uses only the merger estimate, not
exact-list convergence.

For one listed vector, domination and calibration
at contacts give the identity
\begin{equation}\label{eq:exteriorlist}
 U_w=\min_{z\in K_n^*}{T(0,z)+f_w(z)}
       -\min_{z\in K_n^*}\{T_{\rm out}(q,z)+f_w(z)\},
\end{equation}
where $T_{\rm out}$ deletes the private edges.
The second minimum is unchanged by deletion since
an attaining calibrated path from $q$ avoids the
tube. Its value and the price vector are exterior.
The first minimum is an equivariant one-Lipschitz
statistic of the whole terminal row. Enumerate
exterior vectors measurably by first occurrence
in the countable sample. Apply
Proposition~\ref{prop:priced} with the common $G$
to each of them and the copied interval shifted by
the second minimum. Conditional on the exterior,
the probability of any hit on $G$ is at most
$\min(1,p_n N_{\rm out})$ with
$p_n\le C_\epsilon n^\epsilon w_0/S^{1/3}$.
On the common recovery event $N_{\rm out}=N_{\rm true}$.
Unconditionally the union bound is at most
$p_n\EE N_{\rm true}$ plus recovery and approximation
errors, because the bounded conditional union
is at most one on bad exterior copies.
No integrability of the off-event list is needed.
Theorem~\ref{thm:vertex} makes the possible ray
values exactly the sampled values, since either
side of any change occurs on the finite test pair
at sampled slopes and endpoints are ordinary.
Since $S^{1/3}\asymp\sqrt d/\operatorname{polylog}d$,
this proves the upper estimate. At one deterministic
slope the centered increment is tight on scale
$\sqrt d$ by Theorem~\ref{thm:row}. Partition a
bounded scaled interval of positive mass into
unit windows to get a matching supremum lower
bound $c/\sqrt d$.

A genuine mixture varies through the interval of
scalar values between its endpoints with unit
absolute slope in its active shift range, as
proved in Section~\ref{sec:vertex}. In the discrete
case the two breakpoints for the test pair lie in
$\Gamma$ and the mesh equals the spacing of the
admissible coset. Thus the scalar vertex-limit
values in the window are exactly the admissible
values between the minimum and maximum of
the sampled ray list. Every intervening value
is covered by some consecutive jump or plateau
of the finite list. For the scaled score the
centering is $g'(v)d$ and the unit $b(v)Q_n$.
At time zero the limiting scalar horizon is
nondecreasing in $\xi$, with marginal
$N(2\xi r,2r)$. Theorem~\ref{thm:row} gives
joint convergence of the minimum and maximum
to its two endpoint values. Neither endpoint has
an atom at $t$, and rounding the target has
vanishing scaled error. The straddling probability
is the difference of the two marginal distribution
functions. This proves the formula.
\end{proof}

\begin{proposition}[Resolution of the exterior experiment]\label{prop:resolution}
Under the hypotheses and with the same exterior
observations as Theorem~\ref{thm:choose}, let
$P_{\mathrm{opt}}(w_0)$ be the supremum of the
success probabilities over observers. For
$0<\eta<1$,
\[
 c\min(1,w_0/Q_S)\le P_{\mathrm{opt}}(w_0)
       \le C_\eta\min(1,(w_0/Q_S)^{1-\eta}).
\]
\end{proposition}

\begin{proof}
For the lower bound fix a deterministic slope
in the window and let $x$ be its centered rounded
site in column $2S$. The difference $h_w(x)-h_w(q)$
has an exterior copy by the no-return estimate
from $x$ and the avoidance estimate from $q$,
also for the deterministic finite-target sequences.
The error in $h_w(0)-h_w(x)-\ell_w(x)$ is tight in
units $Q_S$. The upper bound is by $T(0,x)$ and
P(i). For the lower bound compare to a calibrated
contact $z$ from $0$ at column $4S$. The forward
estimate gives tight offsets in units $W_S$ and
P(ii) on the deterministic compact contact
windows bounds $T(0,z)-T(x,z)-\ell_w(x)$ below.
Thus the exterior center captures fixed positive
mass within $C Q_S$, including the vanishing
copy error. Partition this error interval into
$O(1+Q_S/w_0)$ deterministic subintervals and
translate one of maximal success probability.

For the upper bound put $F=Q_S/w_0$ and suppose
$F$ large. Move the terminal column to $N'=8S$.
From either start all sampled contacts fit in
windows of offsets $W_{N'}l_F^{C_1}$ about
their respective central lines with error
$O_M(F^{-M})$. Indeed use the equal-leg
recursion of Section~\ref{sec:row} at depths
$2^j N'$, with $O(1+2^{j/3})$ grid lines
and allowances $[l_F(1+j)]^C$. Their failure
sum is $O_M(F^{-M})$ by increasing the
logarithmic power. The preliminary step
bound from scale $N'$ still kills the far
terminal term, since $N'\ge F^3$.
The shift from the actual slope to the
central one costs $O(W_{N'})$ at the
contact.

Apply the proof of Proposition~\ref{prop:priced}
at horizon $N'=8S$ to the entire first contact
window, with this $F$. We check the preliminary
bounds for the enlarged row when $F$ can be much
smaller than $N'$. Take $r_0$ dyadic of order
$w_0^3l_F^P$ as before. On the $O(\log F)$
dyadic scales through $N'$ use the forward-cone
test from step $r_0$ and the same equal-leg
recursion for finite minimizers from zero.
The reference line can be fixed at the central
slope for all destinations, since their relative
secants are $O(l_F^{C_1}/Q_{N'})=o(1)$.
The upper estimates apply by the vanishing
cone error, and the actual endpoint supplies
the terminal bound $l_F^{C_1}$. With
$Z\le l_F^C$ in each of the $O(\log F)$
windows, iteration bounds all dyadic offsets by
a fixed power of $l_F$ with error $O_M(F^{-M})$.
In the strip-excess comparisons there are
only polynomially many pairs in the starting
depth $u$ and $F$, since
$N'=8w_0^3F^3\le8uF^3$ for $u\ge r_0$.
The rest of the comparison and omission proof
is identical, giving a coefficient
$C_\epsilon F^{-1+\epsilon}$ because
$S/w_0^3=F^3$. The private width
$W_Sl_F^{C_*}$ is contained in the actual
tube.

Use the common relative price list on the
interval containing both first-contact windows
on $N'$, of length at most
$d+O(W_{N'}l_F^{C_1})$. By segment subdivision
at the original $W_n$ scale its expected
size is $O(1+l_F^{C_1})$, even though the
passage test is now at the shorter scale.
Relative prices have exact exterior copies
there by the no-return estimate from
$N'$. Use the two minima in
\eqref{eq:exteriorlist} over the respective
contact windows, priced by the same relative
profile. The common-event conditional
union argument costs at most
$C_\epsilon F^{-1+\epsilon}(1+l_F^{C_1})$
plus $O_M(F^{-M})$. Absorb logarithms by
taking $\epsilon<\eta$, and use probability
one for bounded $F$. This proves the result.
\end{proof}

\begin{theorem}\label{thm:circle}
Under the same inputs set $\mu_*=\mu(e_2)$ and
\[
 s_d(u)=d^{1/3}+[d(\mu_*d-|u|)_+]^{1/4}.
\]
For a deterministic $u$, tolerance $w_0\ge1$ and every
$\eta>0$,
\[
 \PP(\operatorname{dist}(u,\mathcal R_d^*)\le w_0)
 \le C_\eta d^\eta\min(1,w_0/s_d(u)).
\]
The supremum of unit-window probabilities over the
whole line is $d^{-1/3+o(1)}$, and the supremum
over centers in any fixed interior band
$|u|\le(\mu_*-\epsilon)d$, $0<\epsilon<\mu_*$,
is $d^{-1/2+o(1)}$. In that band the upper bound
$C_{\eta,\epsilon}d^\eta\min(1,w_0/\sqrt d)$
also holds for a level selected measurably from
all weights in the ball of radius $c_\epsilon d$
about $q$, with seed. With failure $O_{\epsilon,M}(d^{-M})$,
the vertex-limit set contains every admissible
level in the interior band simultaneously.
\end{theorem}

\begin{proof}
Bin the angles dyadically by
$\delta=|e\cdot e_1|$, with one bottom bin
$0\le\delta\le d^{-1/3}$. Write $D$ for
the bin scale, taking $D=d^{-1/3}$ at the
bottom. Put $n=\lceil 8(dD)^{3/2}\rceil$
and $s=Q_n\asymp\sqrt{dD}$. In finitely many
signed coordinate charts take cells of
slope width $1/s$. When the longitudinal
axis is parallel to $q$ use the trailing
site as the hidden start, interchanging
$0,q$ and changing both score and target
sign if needed. Otherwise keep $0$.
The other site has coordinates $p$ with
$0\le p_1\le d$ and $|p_2-vp_1|\le CW_n$
for the cell center $v$, with lower bound
$cW_n$ off the bottom bin. This is the
identity $|p_2-vp_1|=d\delta\sqrt{1+v^2}$
at the cell center.

Each cell has the bound from
\eqref{eq:exteriorlist} with $s$ replacing
$\sqrt d$ and a factor $d^\eta$.
Indeed hide a tube of depth comparable
to $n/(\log n)^{B_0}$. In the bottom bin
$p_1=d$ and a visit to the tube would
require a backward displacement of order
$d$, excluded by Lemma~\ref{lem:steps}.
In other bins the transverse separation
precludes visits for steps less than
$c'W_n$, and a later visit must be within
$CS$ steps by advance. Its possible
offset change $C_M W_S\log n+CS/s=o(W_n)$
excludes it as before. Both contact
windows on column $n$ fit in one
polylogarithmically enlarged interval.
For a seam use one-sided cells including
the deterministic seam slope. The
fractional-cover estimate and one-field
limit work with these slopes in the
closed chart, and the short chords
have bounded physical slopes in its
enlargement. No two-sided local
process limit at the seam is needed.

Write $F(e)=D\mu(e)e_2$ with the original
score sign. Off an event $O_M(d^{-M})$
all simultaneous ray scores in a bin satisfy
\begin{equation}\label{eq:shape-score}
 |U-dF(e)|\le C_M s(\log d)^C.
\end{equation}
At each sampled slope, contacts from both
sites with column $n$ bracket the score
by the finite-target differences there.
The two chords to each contact have
longitudinal length comparable to $n$ and
offsets from their own direction
$O_M(W_n(\log d)^C)$ by the step bound.
P(i) on the polynomial box and quadratic
Taylor expansion bound the reduced costs
by a power of the logarithm times
$Q_n+W_n^2/n=2s$. Use the two side
limits and add the finitely many bin
endpoints to the sampled slopes.
This transfers the bracket to all ray
fields by Theorem~\ref{thm:vertex}.

In angular coordinates the magnitude
of $F'$ is comparable to $\delta$.
The Hessian of the homogeneous norm
vanishes on its radial line and has a
positive bounded tangential eigenvalue,
so its pairing with $e_2$ has precisely
this factor. The derivative has constant
sign on each open half-circle between
vertical poles. Integration gives
$\mu_*-|F(e)|\asymp\delta^2$, with
the compact middle controlled by positive
curvature. For $w_0\le s_d(u)$, if a
cell is eligible under \eqref{eq:shape-score},
\[
 s_d(u)^4\le C\{d^{4/3}+d^2D^2
                  +ds(\log d)^C+ds_d(u)\}.
\]
Here $s\ge d^{1/3}$ and $d^2D^2\asymp s^4$.
Absorbing the last term yields
$s_d(u)\le C s(\log d)^{C'}$. Thus the
total eligible output width in a bin
is a polylogarithmic multiple of $s$.
Off the bottom bin the $F'$ bound
allows only polylogarithmically many
cells since $s/(dD)\asymp1/s$.
The bottom bin has boundedly many.
Sum cell upper estimates with a
smaller preliminary power loss over
the eligible cells and $O(\log d)$ bins.
Widths above $s_d(u)$ are trivial.
This proves the deterministic-level
bound.

For a ball-measurable level in the
interior band, take $w_0\le\sqrt d$.
Only cells with $\delta\ge c(\epsilon)>0$
are eligible by \eqref{eq:shape-score}.
Here $n\asymp_\epsilon d^{3/2}$.
Always hide the start $0$ and allow the
other site's longitudinal coordinate
as low as $-d$. Since $d=o(S)$ the
avoidance proof only replaces $CS$ by
$C(S+d)$. The observed ball misses the
private tube for small fixed $c_\epsilon$
by transverse separation. For each
deterministic cell $i$ let $E_i$ be
eligibility of the chosen level under
the deterministic enlarged shape window.
Only polylogarithmically many $E_i$
can hold in each realization. Compute
the terminal price list using just
the half-plane from column $n/2$ on.
This agrees with the true list except
with arbitrarily small inverse
polynomial probability, by the all-visit
estimate from its terminal-row starts.
Truncate at $d^3$ entries. The mean of
this truncated list is polylogarithmic,
and the chance of truncating a true
list is $O(d^{-3}\operatorname{polylog}d)$
per cell. Its size is independent of
$E_i$, since the ball is outside the
half-plane. Apply the joint-event
estimate \eqref{eq:priced} to each entry
on $E_i$ and its existence event.
Summing gives a polylogarithmic multiple
of the single-cell coefficient times
$\sum_i\PP(E_i)$, itself polylogarithmic.
The truncation and all recovery errors
remain negligible after the polynomial
union over cells. This proves the
observed-level version.

At the vertical pole, the fluctuation
at the two fixed longitudinal sites
has tight scale $d^{1/3}$ by the
time-separated field convergence in
Theorem~\ref{thm:row}. At the horizontal
direction the centered score is tight
on scale $\sqrt d$ around zero.
Partition positive-mass intervals
into unit windows for the two respective
supremum lower bounds. At both vertical
directions \eqref{eq:shape-score}
straddles the entire interior band.
The finite relative list on the full
circle follows from finitely many
charts. Traversing its successive
values and using the lattice
interpolation of Theorem~\ref{thm:vertex}
gives every admissible level in the
band on this same event.
\end{proof}

\section{The best continuation through a prescribed site}\label{sec:continuation}

For a destination $z$, imposing the stop at $q$ costs
$T(0,q)+T(q,z)-T(0,z)$ above the free minimum.
Define the optimal escaping slack by
\[
 D_d=\lim_{R\to\infty}\inf_{|z|\ge R}
              \{T(0,q)+T(q,z)-T(0,z)\}.
\]
By compactness and the extremal classification at
every direction,
$D_d=T(0,q)-\max\mathcal R_d^*$. In fact the
vertex boundary is compact and its mixtures
lie between the ray extremes for this score.
The maximum is therefore attained by a pure
field. A simple ray through $q$ implies zero
slack.

\begin{theorem}\label{thm:cont}
Assume P and L as in Theorems~\ref{thm:row}
and~\ref{thm:vertex}. In the chart along $e_2$,
let $b=b(0)$. Then
$D_d/(b d^{1/3})\Rightarrow D$, where
\[
 D=\inf_{\xi\in\R}\sup_{x\in\R}
    \{A(x)-A(0)+G_\xi(x)\}.
\]
Here $A(x)=\calL(0,0;x,1)$ and $G_\xi$ is an
independent stationary horizon with both one-sided
values in the infimum at each slope. The law is absolutely continuous, positive
almost surely and satisfies
$\PP(D\le\varepsilon)\asymp\varepsilon^2$ for
$0<\varepsilon\le1$. Separately, for
$1\le w_0\le d^{1/3}$ and every $\eta>0$,
\[
 \PP(D_d\le w_0)\le
 C_\eta d^\eta w_0^2/d^{2/3}.
\]
\end{theorem}

\begin{proof}[Convergence of the optimized cost]
In the chart with $n=d$ and longitudinal axis
$e_2$, the variables
$(U-\mu_*d)/(bQ_d)$ on a bounded local slope
interval converge jointly with
$(\mu_*d-T(0,q))/(bQ_d)$ by
Theorem~\ref{thm:row}. The supremum is continuous
under the common angular time change, with left
values supplied by approach from below.
BSS Theorem~5.1(ii),(iv),(v) gives the exact
backward relation
\[
 W^{\xi+}(0,1;0,0)=-\sup_x(A(x)+G_\xi(x)).
\]
The independent future defining $G$ and the
field up to time one have independent restrictions,
by BSS Theorem~5.3 and independent time increments.
Consequently the restricted slack has the stated
variational limit on compact slope intervals.

For localization in angle, the bound in
\eqref{eq:shape-score} has the following single-cell
strengthening. In each deterministic bin cell,
$\sup|U-dF(e)|/s$ has a uniform stretched
exponential tail. Indeed the two first-contact
bounds from the moving-ray estimate in
Section~\ref{sec:row} give offsets at most $H W_n$
in the central frame with a stretched exponential
allowance. The two start offsets in this frame
are comparably bounded and the contact distances
are comparable to $n$. Use P(ii) in this same
deterministic frame for the four costs in the
comparison, with logarithmic offset allowance
and curvature. Their deviations from their tangent
costs are bounded by a polynomial in $1+H+Z$
times $Q_n$. The center value and $dF(e)$
differ by $O(dD/s)=O(s)$ within the cell,
using the angular derivative bound. Small
relative slopes and the forward-cone prerequisites
fail with stretched exponential probability in
$n$ after a small power truncation of $H$.
To cover all deviation thresholds, this failure
bound suffices up to any fixed polynomial
threshold in $n$ by reducing the stretched
exponential exponent. Above such thresholds
use $|U|\le T(0,q)$ and the prescribed vertical
path tail, with $d=O(n)$. This establishes
the claimed tail uniformly in the cells.

For a bin write $L_0=Dd^{1/3}$. The shape
deficit from the positive vertical value is
at least $cd^{1/3}L_0^2$ away from that pole
and the comparable negative cap. Divided by
$s$, this is at least $cL_0^{3/2}$. There are
at most $C(1+L_0^{3/2})$ cells in the bin.
The tail just proved sums over large $L_0$
with a bound tending to zero as the lower
cutoff increases. The negative pole with bounded
$L_0$ has deficit of order $d$. A
single positive vertical score is tight after
centering on scale $d^{1/3}$. Hence the
maximizing direction is in a tight local window
about that pole. Taking increasing compact
intervals proves convergence to $D$.
\end{proof}

\begin{proof}[The law of the limiting slack]
For $k\le\xi\le k+1$ directional monotonicity
on the two spatial halves gives a necessary
condition for cost at most $\varepsilon$. The two inequalities are
\[
 \begin{cases}
 A(x)-A(0)+G_k(x)\le\varepsilon,&0\le x\le1,\\
 A(x)-A(0)+G_{k+1}(x)\le\varepsilon,&-1\le x\le0.
 \end{cases}
\]
The indicated horizon halves are independent,
by \cite[Theorem 6.2]{Shen} on finite ordered
partitions and then continuity. The larger slope
is on the left, the smaller on the right.
For $0\le t\le2$, stationarity of the Airy line
after adding the parabola gives
\[
 A(-1+t)-A(-1)\ \stackrel{\rm law}{=}\ A(t)-A(0)+2t .
\]
By \cite[Theorem 1.1]{Wiener} on $[0,2]$, these
increments have a bounded density relative to
variance-two Brownian motion with drift $2$.
After recentering at zero, that reference law
has independent right and reversed left halves
with outward drifts $2$ and $-2$, independent
also of $G$. Thus the probability of the displayed
condition is at most $C p(2k+2)p(-2(k+1)-2)$, where
\[
 p(a)=\PP\left(\max_{0\le t\le1}(2B_t+at)
                         \le\varepsilon\right)
\]
and $B$ is standard Brownian motion. For
$a\ge0$, changing drift at time one and using
the upper bound on the endpoint gives
$p(a)\le C\varepsilon\exp(a\varepsilon/4-a^2/8)$.
For $a\le0$ the reflection formula
\[
 p(a)=\Phi_{\rm G}((\varepsilon-a)/2)
       -e^{a\varepsilon/2}\Phi_{\rm G}((-\varepsilon-a)/2)
\]
gives $p(a)\le C(1+|a|)\varepsilon$. Summing
over integers yields $O(\varepsilon^2)$.
The infimum can use rational slopes since it
optimizes one Busemann increment with one-sided
limits, and enlargement then reduction of
the tolerance handles its possible nonattainment.
Evaluating at $x=1$ or $x=-1$ gives coercivity
in the slope by the normal tails at integer
slopes and monotonicity between them.

For the lower bound write $H=A+G_0$ and let
$M_H=\max H$, with maximizer $X$. Parabolic
decay gives finiteness, and Brownian absolute
continuity on compacts gives uniqueness.
Indeed the increments of $H/\sqrt2$ are
absolutely continuous relative to Brownian
motion of variance rate two by
\cite[Theorem 1.1]{Wiener} and independence of $G_0$.
On a translated compact interval the parabolic
translation adds a linear drift, which preserves
absolute continuity by the Brownian drift formula.
Dauvergne, Sarkar and Vir\'ag
\cite[Lemma 4.5]{DSV} show that
$\varepsilon^{-1}\sup_{|u|\le\varepsilon^2}
 (M_H-H(X+u))$ is tight. Choose fixed $R,C$
large so that with probability at least
$1/2$, $|X|\le R-1$ and this supremum
before division is at most $C\varepsilon$.
Then the expected length in $[-R,R]$
within $C\varepsilon$ of the maximum is
at least $\varepsilon^2$.
For each deterministic $x$, stationarity of
$A(y)+y^2$ and of Brownian increments gives
\[
 M_H-H(x)\ \stackrel{\rm law}{=}
 \sup_y\{A(y)-A(0)+G_{-x}(y)\}.
\]
The drift is $-2xy$ in the displacement $y$
after translating the parabola. The right
side is a single-direction competitor in $D$.
Integrating in $x$ gives
$2R\PP(D\le C\varepsilon)\ge\varepsilon^2$.
Rescale the tolerance and use monotonicity
to extend the comparison up to one.

The upper estimate excludes zero. On $D>0$,
coercivity gives an integer $K$ with the
same infimum on $[-K,K]$. Each fixed integer endpoint
is almost surely an ordinary direction, so the restricted
infimum is recovered by rational slopes in this interval.
Uniform smallness
of all profiles near zero for these slopes
follows by bounding them between $G_{-K}$
and $G_K$ on each half and using continuity.
For some integer $j$ every supremum over
$x$ in this interval of slopes can therefore
be restricted to $|x|\ge1/j$. For fixed
$K,j$ the resulting expression is
\[
 \inf_{\xi\in\mathbb Q\cap[-K,K]}
       \sup_{|x|\ge1/j}\{A(x)+G_\xi(x)\}-A(0).
\]
On the event where these cutoffs work it
equals $D$. Conditional on the exterior
of $(-1/j,1/j)$, the lower Airy lines
and the independent horizon, the first
term is known and $A(0)$ has a density
by Brownian Gibbs. Thus it charges no
fixed null set. Taking the countable
union over $K,j$ proves absolute continuity.
\end{proof}

\begin{proof}[A separate bound at lattice tolerance]
First consider two independent landscapes between
times $0$ and $t\in[3/4,1]$, with
$L_i(x,y)=\calL_i(x,0;y,t)$. Fix
$H=(\log K)^B$ and $u=C H^C K^{-1/3}$.
We claim
\begin{multline}\label{eq:twoends}
 \PP\left(\exists\ |y_1|,|y_2|\le CH:
    \sup_{|x|\le1}\sum_{i=1}^2
         [L_i(x,y_i)-L_i(0,y_i)]\le u\right)\\
 \le K^{-2/3}(\log K)^{C'} .
\end{multline}
Attach independent futures to the two slabs.
Use the horizons in directions $-J,J$ with
$J=H^2$. Except with probability at most
$K^{-10}$, every maximizer of the backward
variational formula in direction $-J$ from
$0\le x\le1$ is below $-CH$ at time $t$.
For direction $J$ and $-1\le x\le0$ it is
above $CH$. In the first case the objective
parabola is
$tJ^2-2Jx-(z-x+tJ)^2/t$. Compare at
$z=x-tJ$ to see a loss of at least
$c(J^2+z^2)$ for $z\ge-CH$. Brownian
maximal tails about the linear drift and
the uniform landscape parabolic estimate
\cite[Theorem 2.5]{Networks} bound their
errors by $J^{3/2}$ on $[-4J,4J]$ and
by corresponding powers on doubled
intervals. The summed failure meets
the stated bound by choosing $B$ large.
Reflection gives the other case.

For $0\le x\le1$, a maximizing $z$
of the negative direction gives
\[
 W_i^{-J}(x,0;0,0)\le L_i(x,z)-L_i(0,z)
                       \le L_i(x,y_i)-L_i(0,y_i).
\]
The first inequality compares at the same
terminal for $0$, and the second uses the
planar quadrangle inequality at $z<y_i$.
For negative $x$ use the positive direction and reverse
the two terminal orders in the quadrangle comparison.
For $s\in[0,1]$, the right envelope in each slab is
$W_i^{-J}(s,0;0,0)$, with mean $-2Js$, and the left
envelope is $W_i^{J}(-s,0;0,0)$, also with mean $-2Js$.
The slopes in a spatial partition are $J$ on the left
and $-J$ on the right. Shen's ordering gives independence
of the two increment processes, first on finite partitions
and then on the two intervals by continuity
\cite[Theorem 6.2]{Shen}. The independent slabs add the
variances and the drifts. This gives two independent
variance-rate-four Brownian halves with outward drift $-4J$.
Thus the desired probability is at most
$C(1+J)^2 u^2+K^{-10}$ by the drifted
reflection bound, proving
\eqref{eq:twoends} uniformly over free
terminal choices.

In the lattice center coordinates at $q$,
reflect only the longitudinal axis on the
left. If $D_d\le w_0$, concatenate a
minimizer from $0$ to $q$ with the ray
from $q$ of a maximizing side field.
At every later vertex its excess is at
most $w_0$, since the score along that ray
decreases to the maximal score by
additivity from $q$. Every subwalk of
this concatenation has excess at most
$w_0$, by replacing it in the walk.
Each half is separately exact. By
\eqref{eq:shape-score} and P(i), its
forward direction is within
$d^{-1/3}(\log d)^C$ of the positive
longitudinal axis, with failure
$O_M(d^{-M})$. Indeed the deficit at
bin scale $L_0=Dd^{1/3}$ is of order
$d^{1/3}L_0^2$ while the allowed
deviations cost at most
$C d^{1/3}L_0^{1/2}(\log d)^C$.
This also excludes the negative pole.

Take dyadic depths from
$j_0=\lceil\epsilon_0\log_2 d\rceil$
to $J_0=\lfloor\log_2 d\rfloor-2$ on
both sides, in slope-zero frames.
The logarithmic bounds for all the
first visits now follow from the
step estimate and the angular bound.
Strip excesses are controlled as in
Section~\ref{sec:three}, with failure
$O_M(d^{-M})$. Test consecutive strips
$[r,R]=[2^i,2^{i+k}]$ with $R=Kr$
and $Q_r\ge w_0$. Let $y_\pm$ be the
transverse first-contact coordinates at
$R$. By \eqref{eq:geometric} and the
price propagation \eqref{eq:priceprop}
on the two exact halves, outside at
most $\tau\log_2 d/k$ omissions
(after logarithmic boundary trimming),
\begin{equation}\label{eq:centerconnect}
\begin{aligned}
 |y_\pm|&\le CHW_R,\\
 \D_\pm(0,y_\pm)&\le T(q,(\pm R,y_\pm))
                         -r\mu_*+C H^C Q_r,\\
 T((-r,x),(r,x))&\le 2r\mu_*+CH^C Q_r
                    \qquad (|x|\le a(0)W_R).
\end{aligned}
\end{equation}
For the second line join the centered
site at $r$ to the actual contact at
$2r$ by its short strip and continue
to $R$ by the next strip. The actual
suffix between those contacts is
freely minimizing and its strip excess
is negligible. The lower prefix price
and the short strip price are those
in \eqref{eq:priceprop}. Subtraction
of the tangent loses exactly $r\mu_*$.

For \eqref{eq:centerconnect}, concatenate
parallel strips at height $x$ from
$r_0=2^{j_0}$ to $r$ on both sides and
use P(i) on the inner crossing
between depths $\pm r_0$ at that height.
The inner error is bounded by
$Q_{r_0}(\log d)^C$ by polynomial union.
In a leg of depth $2^j$ its
P(ii) offset allowance is
$O(1+k+i-j)$ since $|x|\le a(0)W_R$.
Use the strip-only allowances of the
two outward recursions, including the
parallel comparisons in their definition.
The total price error divided by $Q_r$
is bounded by
\[
 C2^{-(i-j_0)/3}(\log d)^C
 +C\sum_{j=j_0}^{i-1}2^{-(i-j)/3}(1+V_j+k+i-j)^C
\]
on each side. Split the geometric
weights as in \eqref{eq:priceprop}.
This is bounded by a polynomial in
$k$ and $\max_j\lambda^{|i-j|}V_j^C$
after the boundary trim. Use the same
omission estimate with an enlarged
fixed power of $\log K$ and sufficiently
small allowed fraction per side.
No central connector is included among
the independent strip tests.

Let $C_{\rm old}$ be the cost of the concatenated subwalk
between the two contacts at depth $R$. Since the two halves
are exact, $C_{\rm old}$ is the sum of their free costs from
$q$. For every allowed $x$, a competitor uses the two
outer strips joined by a free connector from $(-r,x)$ to
$(r,x)$. The excess of the old subwalk is at most $w_0$,
so its cost is at most the competitor cost plus $w_0$.
Adding the second line of \eqref{eq:centerconnect} on the
two sides and using its last line now gives
\[
 \max_{|x|\le a(0)W_R}\sum_\pm
  [\D_\pm(0,y_\pm)-\D_\pm(x,y_\pm)]
       \le C H^C Q_r .
\]
The two tangent terms $r\mu_*$ cancel
the leading connector price and
$w_0\le Q_r$. The event that there
exist two allowed contact heights
satisfying this inequality uses only
the two outer strips. For fixed $K$,
P(ii) over the polynomial endpoint set
and L give convergence of their
scaled fields to independent
landscape slabs. Strip independence
gives joint convergence. On compact endpoint windows the
minimum over the two terminal heights of the maximum
over the central heights is a continuous functional in
the uniform norm. The lattice mesh approximates these
windows, so its minimum of maxima converges in law to
the continuum one. Apply the closed upper bound for the
event that this minimum is at most the tolerance.
The cost sign in the inequality
becomes that in \eqref{eq:twoends}.
Its tolerance in $b(0)Q_R$ units is
$C H^C K^{-1/3}$. Therefore a scale
test costs at most $K^{-\beta}$
for any fixed $\beta<2/3$, by fixing
$K$ sufficiently large and then
taking the starting scale large.

Tests are independent across scale
ranges by deletion of the face edges.
There are at least
\[
 \frac{\log_2 d-\max(\epsilon_0\log_2 d,
                         3\log_2 w_0)-O(\log\log d)}{k}-O(1)
\]
trials, denoted by $l$ when positive.
Pay for all deterministic subsets
with $2^l K^{-\beta(l-\tau\log_2 d/k)}$
and add the exceptional probability.
Choose $\beta$ near $2/3$,
$\epsilon_0,\tau$ small and $k$ large
in that order. The result is at most
$C_\eta d^\eta w_0^2/d^{2/3}$,
using probability one when the
right side is already at least one.
The limiting comparison concerns fixed scaled tolerances.
The independent strip argument supplies the stated upper
bound down to one lattice unit. A matching lower estimate
at shrinking lattice tolerances remains open here.
\end{proof}

The qualitative extension probability for a prescribed
site is studied in \cite[Theorem 1.1]{AHH}. The
optimized slack above also includes trajectories
that need not extend through that site at zero cost.
The bounds here do not identify the mass of zero or
give a lower estimate at one lattice unit.

\Needspace{12\baselineskip}
\section*{AI disclosure}

This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}